\ifdefined\pdftrailerid\pdftrailerid{}\pdfinfoomitdate=1\fi
\documentclass[11pt,a4paper]{amsart}
\usepackage{xcolor}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}\newtheorem{remark}[theorem]{Remark}
\newcommand{\NN}{\mathbb N_0}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\CC}{\mathbb C}
\newcommand{\one}{\mathbf1}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\coker}{\operatorname{coker}}
\definecolor{JournalInk}{RGB}{24,58,96}
\hypersetup{colorlinks=true,linkcolor=JournalInk,citecolor=JournalInk,urlcolor=JournalInk,
 pdfauthor={Eren Ercan},pdftitle={Universality and Doubly Exponential Resolutions of Tensor Invariants},bookmarksnumbered=true,bookmarksdepth=2}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\theoremstyle{definition}
\newtheorem{researchquestion}{Question}
\title[Resolutions of tensor invariants]{Universality and Doubly Exponential Resolutions of Tensor Invariants}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\begin{document}

\begin{abstract}
Every numerical semigroup occurs as the nonvanishing invariant degrees of a critical six-factor tensor, divided by its local dimension. That dimension is at most fourteen times the total binary length of the generators. For $A_N=\mathbb C[(\mathbb C^N)^{\otimes6}]^{\mathrm{SL}_N^6}$, every polynomial presentation requires at least $a_N=2^{\lfloor(N+7)/23\rfloor}$ generators and every finite free resolution has total rank at least $2^{\max(0,a_N-N^6)}$. Binomial bounds give doubly exponential ranks throughout a growing interval of individual syzygies. The same growth occurs for invariants of one matrix and one sextic form. First-degree nonvanishing is NP-complete even under a line-or-cusp promise. Existence of a gap beyond a threshold is $\Sigma_2^{\mathrm P}$-complete. We also realize arbitrary numerical semigroups as activation spectra of collective singlet projections and classify integer dilation spectra for intersections of three partition-matroid base polytopes.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}

Let $t\in(\mathbb C^N)^{\otimes q}$, and let $E(t)$ denote the degrees
of homogeneous $\mathrm{SL}_N^q$-invariant polynomials that do not vanish
at $t$.  Multiplication of invariants makes $E(t)$ an additive monoid.
For a critical unit tensor every one-party reduced density matrix is
$I_N/N$, and the tensor has minimum norm on its special-linear orbit.
This geometric condition leaves substantial freedom in the degree monoid.
We determine that freedom constructively for six tensor factors.

The principal realization theorem specifies every numerical semigroup
$S=\langle a_1,\ldots,a_s\rangle$ as $E(t)/N$.  With
$L=\sum_i(\lfloor\log_2a_i\rfloor+1)$, its local dimension satisfies
$N\le14L$, its support has fewer than $3N$ entries, and its entire sparse
description has $O(L^2)$ bits.  Padding extends the realization to every
local dimension above the constructed value.  The phase group is exactly
$\mu_N$, including phases arising from nonunitary stabilizer elements,
and the support incidence lattice is saturated.  Thus the construction
prescribes the gaps after both the stabilizer period and the integral
support obstruction have been fixed.

The construction passes from a binary addition circuit to a zero--one
balance system and then to a tripartite hypergraph.  The second passage
has transportation-polytopal fibers and an explicit cokernel isomorphism.
Pairing each of the three tensor factors with an identical copy gives a
positive diagonal operator whose invariant projection is a positive
compression.  This identifies nonvanishing exactly with nonnegative
integer balance.  The complete integral maps are essential: real
feasibility and lattice saturation alone do not specify the degree monoid.

Degree monoids and stabilizer periods are central objects in the study
of tensor orbit closures; B\"urgisser and Ikenmeyer develop their relation
to fundamental invariants and nonnormality~\cite{c188-BurgisserIkenmeyer2015}.
Our realization makes every numerical-semigroup curve an invariant
quotient of a six-factor critical tensor orbit closure.  For example,
the cusp $y^2=x^{2g+1}$ occurs in local dimension $O(\log(g+1))$.
A uniform exponential conductor bound proves this dimension order
optimal within the positive paired class.

A further compressed construction takes a single binary integer $a$
and realizes the ordinary numerical semigroup $\{0\}\cup[a,\infty)$
in dimension $O(\log a)$.  Its quotient
$\mathbb C[z^a,z^{a+1},\ldots,z^{2a-1}]$ has embedding dimension $a$,
although the tensor has only $O(\log a)$ supported coordinates.
Every algebra generating set of this quotient, and consequently every
generating set of the ambient invariant algebra, has at least $a$
members.  The worst-case embedding dimension of these one-dimensional
quotients is $\exp(\Theta(N))$ in every sufficiently large local dimension.

This generator bound forces a larger homological obstruction in the
full ambient invariant algebra.  For every $N\ge16$, put
$a_N=2^{\lfloor(N+7)/23\rfloor}$ and
$A_N=\mathbb C[(\mathbb C^N)^{\otimes6}]^{\mathrm{SL}_N^6}$.
If $P=\mathbb C[y_1,\ldots,y_m]\twoheadrightarrow A_N$ is any
polynomial presentation and $c=m-\dim A_N$, then every finite free
resolution satisfies
\[
 \operatorname{rank}_P F_i\ge\binom ci\quad(0\le i\le c),
 \qquad
 \sum_i\operatorname{rank}_P F_i\ge2^c
     \ge2^{\max\{0,a_N-N^6\}}.
\]
Thus its length is exponential and its total rank is doubly exponential
in $N$.  The presentation may be nonhomogeneous and nonminimal.
The proof localizes at its prime kernel, where the invariant algebra
becomes the residue field of a regular local ring and the Koszul
resolution gives every individual rank bound.
Section~\ref{sec:double-exponential-syzygies} also gives the complete
Betti numbers of the curve quotients and transfers the lower bounds
to invariants of one matrix and one sextic form.

The same construction describes collective quantum measurements.
The probability that all parties obtain the local singlet outcome on
$m$ copies is positive exactly when $m\in E(t)$.  Its degree-two root
is a member of the singlet-projection family of entanglement monotones
introduced by Sugita~\cite{c188-Sugita2008}.  We prescribe the complete
zero/nonzero pattern of this family while every local marginal remains
maximally mixed.  For every $N\ge12$, an explicit sparse critical tensor
has first nonzero degree
$N F_{\lfloor(N+3)/5\rfloor}=\Theta(N\varphi^{N/5})$ and conductor
of exponential order.  Derksen and Makam established exponential
degree lower bounds for other tensor actions~\cite{c188-DerksenMakam2020};
the constructions here give exact degree spectra, fixed six-factor
format, and explicit critical representatives with prescribed phase
and lattice data.

The complexity statements concern exact degree nonvanishing for these
already critical inputs.  The first admissible degree is NP-complete
even under a line-or-cusp promise, by a reduction from bounded-degree
tripartite matching.  The last missing degree has the complexity of
the Frobenius problem: the binary realization transfers Matsubara's
$\Sigma_2^{\mathrm P}$-completeness theorem~\cite{c188-Matsubara2016}.
We prove a matching upper bound on the full promised hypergraph class
by bounding the degree coordinates of its integral cone generators.
For every strictly positive balanced support with normalized period one,
we also prove an eventual polynomial lower bound on singlet-projection
probability.  Its degree-two root consequently converges to one.  The
prescribed finite gaps and the asymptotic value are therefore controlled
in the same construction.

The integral construction also gives a direct matroid statement.
Intersections of three partition-matroid base polytopes realize exactly
the additive submonoids of $\mathbb Z_{\ge0}$ containing a positive
integer as their integer dilation spectra.  For a numerical semigroup
with generator binary length $L$, the construction has rank at most
$14L$, fewer than three times that rank elements, a strictly positive
rational feasible point, and a saturated incidence lattice containing
the unit balance vector.  The worst possible first feasible dilation
has exponential order in the rank.  Section~\ref{sec:three-matroid-spectra}
proves these statements and compares them with transportation-polytope
universality.

\section{The realization theorem}

For $t\in (\CC^N)^{\otimes 6}$, write
\[
 E(t)=\{m\in\NN:\text{some homogeneous }\SL_N^6\text{-invariant of degree }m
                  \text{ is nonzero at }t\}.
\]
The degree zero is included.  A unit tensor is critical if each of its
six one-factor reduced density matrices is $I_N/N$.  Its phase group is
$\{\lambda\in\CC^*:gt=\lambda t\text{ for some }g\in\SL_N^6\}$.
The support incidence matrix has one column for each nonzero coordinate
and one row for each local basis label in each factor.

\begin{theorem}\label{entry1}\label{orig188-1}\label{thm:binary}
Let $S=\langle a_1,\ldots,a_s\rangle\subseteq\NN$ be a numerical semigroup,
where every $a_i$ is positive, and set
\[
 L=\sum_{i=1}^s\bigl(\lfloor\log_2a_i\rfloor+1\bigr).
\]
There is a deterministic polynomial-time construction, from the binary
integers $a_i$, of an integer $2\le N\le14L$ and a critical unit tensor
$t_S\in(\overline{\QQ}^{\,N})^{\otimes6}$ with the following properties.
\begin{enumerate}
\item Its exact invariant-degree semigroup is $E(t_S)=NS$.
\item It has fewer than $3N$ nonzero coordinates, all positive square
roots of rational numbers.  Their squares have denominators at most
$2sN\max_i a_i$ when $s\ge2$.  A sparse exact description, specifying
each coordinate as the positive square root of a rational, has $O(L^2)$ bits.
\item Its phase group is $\mu_N$.  Its support incidence lattice is
saturated and contains the all-ones marginal vector.
\item For $X_S=\overline{\GL_N^6t_S}$,
\[
 \CC[X_S]^{\SL_N^6}\simeq\CC[z^a:a\in S]
\]
after dividing the invariant grading by $N$.
\end{enumerate}
If $s\ge2$, the construction has the more precise parameters
\begin{align*}
 C&=\sum_i\lfloor\log_2a_i\rfloor,\\
 A&=\sum_i\bigl(\lfloor\log_2a_i\rfloor+
                   \operatorname{popcount}(a_i)-1\bigr)+s-2,\\
 N&=4C+5A+2,\qquad |\operatorname{supp}t_S|=8C+13A+4.
\end{align*}
\end{theorem}

The field generated by the square roots is allowed to depend on the input.
The polynomial encoding consists of the rational squares, rather than a
single primitive element for this field.  Section~\ref{sec:rational-equal} gives an equal-amplitude rational
realization with dimension bounded in terms of the sum of the generators.
The binary construction above has dimension bounded by their total
encoding length and permits unequal positive amplitudes.

\section{A binary circuit as a balance system}

We first construct a zero--one matrix $A_0$ for which the nonnegative integer
solutions of $A_0x=k\one$ project exactly to the representations
$k=\sum_i a_it_i$.  We use $A_0$ for the matrix and $A$ for the number of
addition gates in Theorem~\ref{thm:binary}.

A copy gate with input $x$ introduces fresh variables $x',h$ and the rows
\begin{equation}\label{eq:copy}
 x+h=k,\qquad x'+h=k.
\end{equation}
It imposes $x'=x$.  An addition gate with distinct inputs $x,y$ introduces
fresh variables $z,h$ and the rows
\begin{equation}\label{eq:add}
 x+y+h=k,\qquad z+h=k.
\end{equation}
It imposes $z=x+y$.  Every row is zero--one, with degree two or three.

For each input variable $t_i$, read the binary expansion of $a_i$ from left
to right, starting with the first digit $1$ and current value $t_i$.
For each later digit, copy the current value and add the two distinct
copies.  If that digit is $1$, add $t_i$ to the doubled value.  All outputs
are fresh variables, so every addition has distinct inputs.  The final
output is $p_i=a_it_i$; when $a_i=1$, set $p_i=t_i$.
This uses $\lfloor\log_2a_i\rfloor$ copy gates and
$\lfloor\log_2a_i\rfloor+\operatorname{popcount}(a_i)-1$ addition gates.

For $s\ge2$, sum $p_1,\ldots,p_{s-1}$ using $s-2$ addition gates, taking
the partial sum to be $p_1$ when $s=2$.  Finally impose the single row
\begin{equation}\label{eq:final}
 p_1+\cdots+p_{s-1}+p_s=k,
\end{equation}
where the first $s-1$ terms are represented by their last partial-sum
variable.  Thus this row has two distinct variables.  In particular, we
do not introduce an addition gate whose output is the complete sum $k$.

\begin{lemma}\label{entry2}\label{orig188-2}\label{lem:circuit}
The resulting matrix $A_0$ has $r=2(C+A)+1$ rows and
$u=s+2(C+A)$ columns.  No row or column is zero.  For every real $k\ge0$,
projection to $(t_1,\ldots,t_s)$ gives a bijection
\[
 \{x\in\mathbb R_{\ge0}^{u}:A_0x=k\one\}
 \longrightarrow
 \{t\in\mathbb R_{\ge0}^{s}:\textstyle\sum_i a_it_i=k\}.
\]
The bijection and its inverse have integer coefficients when $k$ is retained
as a coordinate, so the same assertion holds for integer points.
Moreover,
\[
 \coker A_0\simeq\ZZ/\gcd(a_1,\ldots,a_s)\ZZ.
\]
At $k=1$ there is a strictly positive rational solution in which every
coordinate lies strictly below one.
\end{lemma}

\begin{proof}
Subtracting the two rows of each gate gives the indicated copy or addition
identity.  Therefore all gate outputs are uniquely determined by the
inputs $t_i$, and \eqref{eq:final} gives $k=\sum_i a_it_i$.
Each slack is $k$ minus the associated output.  A coefficient circuit
has outputs at most $a_it_i$, and a partial sum is at most the full sum.
Consequently all these slacks are nonnegative whenever $t_i\ge0$ and
$k=\sum_i a_it_i$.  All constructions use integral linear expressions.

For the cokernel, use the difference of the two rows of each gate to
eliminate its fresh output variable.  In topological gate order the
changes of output variables have integral triangular matrices with diagonal
entries one.  Each remaining gate row then has a private slack variable
with coefficient one, which can also be eliminated integrally.  This
gives an identity block of size $2(C+A)$ and the single remaining row
$(a_1,\ldots,a_s)$.  These are unimodular row and column operations;
the stated cokernel follows.

For strict positivity, put $t_i=1/(sa_i)$.  The coefficient outputs are
$1/s$.  Every intermediate in such a circuit is positive and at most
$1/s$, and every sum over fewer than $s$ completed outputs is strictly
between zero and one.  Every slack is therefore strictly between zero
and one.  The inputs have the same property because $s\ge2$.
\end{proof}

The augmented solution monoid
\[
 \{(x,k)\in\NN^{u+1}:A_0x-k\one=0\}
\]
is isomorphic to the free monoid $\NN^s$.  Its $s$ generators are the
complete circuit populations obtained by setting one $t_i=1$ and the
others zero; their last coordinates are $a_1,\ldots,a_s$.  This records
the complete integral source, rather than only its degree projection.

\section{An integral tripartite lift}

The following tripartite construction preserves the full balance
semigroup.  Its fibers are transportation polytopes with integral margins.

Let $A_0$ be a zero--one matrix with row set $R$, column set $U$, no zero
row or column, and row degrees $d_R\ge2$.  Let
$I=\{(R,u):(A_0)_{R,u}=1\}$.  Cyclically order the occurrences of each
column $u$, and write $\operatorname{prev}(o)$ for the preceding occurrence.
Construct a tripartite hypergraph with classes
\[
 \{a_R\}\cup\{a_{R,j}:1\le j<d_R\},
 \quad \{b_o:o\in I\},\quad\{c_o:o\in I\},
\]
and edges
\begin{align*}
 X_o&=(a_R,b_o,c_{\operatorname{prev}(o)}),\qquad o=(R,u),\\
 Y_{o,j}&=(a_{R,j},b_o,c_o),\qquad 1\le j<d_R.
\end{align*}
All edges are distinct.  Each class has $N=\sum_Rd_R$ vertices, and
the number of edges is $\sum_Rd_R^2$.  Denote its incidence matrix by $B$.

\begin{lemma}\label{entry3}\label{orig188-3}\label{lem:lift}
For every real $k\ge0$, the map choosing one $X$-coordinate per original
column gives a surjection
\[
 \{(X,Y)\ge0:B(X,Y)=k\one\}
 \longrightarrow \{x\ge0:A_0x=k\one\}.
\]
For integer $k$, this map is surjective on integer points.  Its fibers are
products of transportation polytopes with integral margins.  Furthermore,
\[
 \coker B\simeq\coker A_0\oplus\ZZ^{|R|+|U|}.
\]
Every strictly positive solution $x$ of $A_0x=\one$ with $x_u<1$ has
the strictly positive rational lift
\[
 X_{(R,u)}=x_u,\qquad
 Y_{(R,u),j}=\frac{1-x_u}{d_R-1}.
\]
\end{lemma}

\begin{proof}
The equations at $b_o,c_o$ give
$X_o+\sum_jY_{o,j}=k=X_{\operatorname{next}(o)}+\sum_jY_{o,j}$.
Thus the $X$-variables in the occurrence cycle of a column have one common
value $x_u$.  The equation at $a_R$ becomes $(A_0x)_R=k$.
For each row $R$, the remaining variables form a transportation table with
column sums $k-x_u$ and $d_R-1$ row sums equal to $k$.  Its total column
sum is $(d_R-1)k$.  Nonnegative tables exist because the margins are
nonnegative and have equal totals.  For integer margins, greedily filling
successive rows gives an integer table.  The displayed positive rational
table follows directly when $k=1$.

For the cokernel, take the vertex symbols as generators and the edge
incidence sums as relations.  The $Y$-relations identify every $a_{R,j}$
for a fixed $R$ with a common class $f_R$ and give $c_o=-f_R-b_o$.
Set $d_R'=a_R-f_R$ and $b_o'=b_o+f_R$.  The $X$-relations become
\[
 b_o'-b_{\operatorname{prev}(o)}'+d_R'=0.
\]
Eliminating along the cycle of a column $u$ leaves one free generator
$b'$ and the relation
\[
 \sum_{R:(A_0)_{R,u}=1}d_R'=0.
\]
These are precisely
the column relations of $A_0$.  The classes $f_R$ are also free.  All
substitutions have integral inverses, which proves the cokernel formula.
\end{proof}

If $\gcd(a_i)=1$, Lemmas~\ref{lem:circuit} and~\ref{lem:lift} show
that the column lattice of $B$ is saturated.  It also contains $\one$.
Indeed, Bezout's identity gives integral, possibly signed, $t_i$ with
$\sum_i a_it_i=1$.  The circuit gives an integral signed solution of
$A_0x=\one$.  Each transportation table with these signed integral margins
has an integral signed solution because its row and column totals agree.

\section{From balance populations to invariant degrees}

\begin{lemma}\label{entry4}\label{orig188-4}\label{lem:positive}
Let $\mathcal H$ be a tripartite hypergraph on three classes of size $N$.
Suppose $w_e>0$ and $\sum_{e\ni v}w_e=1$ at every vertex.  Then
\[
 t=\sum_{e=(a,b,c)}\sqrt{w_e/N}\,
 e_a\otimes e_a\otimes e_b\otimes e_b\otimes e_c\otimes e_c
\]
is a critical unit tensor, and
\[
 E(t)=\{Nk:k\in\NN,\ Bx=k\one\text{ for some }x\in\NN^{E(\mathcal H)}\}.
\]
\end{lemma}

\begin{proof}
The total edge weight is $N$, so the norm is one.  Every diagonal marginal
entry is $1/N$.  Every off-diagonal marginal entry vanishes because a second
copy of the changed label is traced out.

Here is the positivity argument for the degree assertion.  Regard $t$,
after grouping paired factors, as the vectorization of the positive
diagonal operator $D$ on $(\CC^N)^{\otimes3}$ whose supported diagonal
entries are $\sqrt{w_e/N}$.  Let $Q_m$ be the orthogonal projection onto
the $\SL_N$-invariants in $(\CC^N)^{\otimes m}$ and let
$P_m=Q_m^{\otimes3}$, after grouping tensor factors.  The invariant spaces
are defined over the reals, so these projections have real matrices.
The projection of $t^{\otimes m}$ onto the six-factor invariant space is
the vectorization of $P_mD^{\otimes m}P_m$.  It is nonzero precisely when
$P_m$ is nonzero on the support of $D^{\otimes m}$, because $D$ is positive.
Homogeneous invariants of degree $m$ detect exactly this projection.

The center forces $m=Nk$.  A coordinate word in $(\CC^N)^{\otimes Nk}$
has nonzero $Q_m$-projection exactly when each label occurs $k$ times.
Necessity follows from the diagonal torus.  For sufficiency, partition the
positions into $k$ blocks containing every label once and contract with a
determinant on each block.  The contraction is nonzero.
The coordinate words in the support of $D^{\otimes m}$ are precisely
ordered lists of hyperedges.  The condition in all three factors therefore
says that their population $x$ satisfies $Bx=k\one$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:binary}]
For $s\ge2$, apply the binary circuit and the tripartite lift.  A copy gate
contributes two rows of degree two, an addition gate contributes degrees
three and two, and the last row has degree two.  Hence
\[
 N=4C+5A+2,\qquad e=8C+13A+4<3N.
\]
Writing $\ell_i=\lfloor\log_2a_i\rfloor$ and
$v_i=\operatorname{popcount}(a_i)-1\le\ell_i$, one obtains
\[
 N=9\sum_i\ell_i+5\sum_i v_i+5s-8
 \le14\sum_i\ell_i+5s-8\le14L.
\]
Use the positive rational point of Lemma~\ref{lem:circuit} and its
positive lift in Lemma~\ref{lem:lift} as the weights $w_e$.
Lemma~\ref{lem:positive} gives the critical tensor and the exact equality
$E(t_S)=NS$.

Every circuit coordinate at $k=1$ is an integer divided by $sa_i$ for
some $i$, or an integer divided by $s$.  The lift divides its complementary
weight by $d_R-1\in\{1,2\}$.  Thus each normalized squared amplitude
$w_e/N$ has denominator at most $2sN\max_i a_i$.  There are $O(L)$
supported coordinates, their index lists have $O(\log L)$ bits, and each
rational square has $O(L)$ bits.  This proves the encoding and runtime
bounds using exact integer arithmetic.

The center of one local special linear factor realizes every phase in
$\mu_N$.  Conversely, if $gt_S=\lambda t_S$, nonzero invariants in
degrees $Na_i$ give $\lambda^{Na_i}=1$ for every $i$.  Their gcd is $N$,
so $\lambda\in\mu_N$.  This covers all complex stabilizer elements.
The tripartite lattice is saturated and contains $\one$.  Duplicating
each of its three row blocks into two factors is a primitive embedding
$\ZZ^{3N}\hookrightarrow\ZZ^{6N}$, which preserves these assertions.

Finally, every point of the dense general-linear orbit is a scalar
multiple of a special-linear translate of $t_S$.  Restriction to the scalar
line is therefore an injective homomorphism
\[
 \CC[X_S]^{\SL_N^6}\longrightarrow\CC[z].
\]
Its degree-$m$ image is $\CC z^m$ exactly when $m\in E(t_S)$ and is
zero otherwise.  Taking invariants is exact for complex reductive groups,
so restriction of ambient polynomial invariants gives all invariant
functions on $X_S$.  The image is consequently $\CC[z^{NS}]$, which is
the stated ring after regrading.

If $s=1$, the numerical-semigroup condition gives $a_1=1$.  Take $N=2$
and $t_S=2^{-1/2}(e_1^{\otimes6}+e_2^{\otimes6})$.  The two disjoint
hyperedges have every nonnegative integer multiplicity, giving all the
assertions, including $E(t_S)=2\NN$.
\end{proof}

\section{Quantitative singularities}

\begin{corollary}\label{entry5}\label{orig188-5}\label{cor:curve}
Every numerical-semigroup curve is the invariant quotient of a six-factor
critical tensor orbit closure with local dimension linear in the binary
length of its semigroup generators.  If $c(S)$ is the conductor and
$g(S)=|\NN\setminus S|$, the quotient has normalization $\CC[z]$,
conductor ideal $z^{c(S)}\CC[z]$, and normalization defect
\[
 \dim_{\CC}\bigl(\CC[z]/\CC[z^S]\bigr)=g(S).
\]
If $S\ne\NN$, the full tensor orbit closure is nonnormal.
\end{corollary}

\begin{proof}
The gcd-one condition gives the same fraction field as $\CC[z]$, and
$z$ is integral over the semigroup ring.  The missing monomials are a basis
of its normalization quotient; the definition of the conductor gives its
conductor ideal.  The invariant subring of a normal domain is normal,
so a nonnormal quotient ring forces the full orbit closure to be nonnormal.
\end{proof}

\begin{corollary}\label{entry6}\label{orig188-6}\label{cor:cusp}
For every $g\ge1$ there is a critical six-factor tensor with local
dimension $N=O(\log(g+1))$, fewer than $3N$ positive coordinates, saturated
support incidence lattice, and phase group $\mu_N$, whose quotient is
\[
 \operatorname{Spec}\CC[x,y]/(y^2-x^{2g+1}).
\]
Its normalization defect is $g$, its conductor in normalized degree is
$2g$, and its first odd normalized invariant degree is $2g+1$.
All even normalized degrees occur.
\end{corollary}

\begin{proof}
Apply the theorem to $S=\langle2,2g+1\rangle$ and identify $x=z^2$,
$y=z^{2g+1}$.  The gaps are precisely $1,3,\ldots,2g-1$.
\end{proof}

The rank of the support lattice and its saturation therefore do not bound
the normalization defect or the conductor by a polynomial in local
dimension.  The binary circuit supplies the polynomial-time encoding and the
logarithmic dimension in Corollary~\ref{cor:cusp}.
Proposition~\ref{prop:sharp-exponential-conductor} will give a uniform
exponential upper bound throughout the positive paired class.

\section{Equal positive rational amplitudes}
\label{sec:rational-equal}

\begin{theorem}\label{entry7}\label{orig188-7}\label{thm:six-factor-universality}
Let $S=\langle a_1,\ldots,a_s\rangle$ be a numerical semigroup and
put $M=\sum_i a_i$.  There are an integer $N\le16M^2$ and a
critical unit tensor
\[
 t_S\in(\mathbb Q^N)^{\otimes6}
\]
whose nonzero coordinates are equal and positive, such that
\[
 E(t_S)=NS.
\]
Its full complex projective stabilizer phase group is $\mu_N$.
Its support incidence lattice is saturated and contains the
all-ones marginal vector.  The tensor has at most $16M^3$ nonzero
coordinates.

Writing $X_S=\overline{\mathrm{GL}_N^6t_S}$, one has
\[
 \mathbb Q[X_S]^{\mathrm{SL}_N^6}\simeq\mathbb Q[z^k:k\in S]
\]
after dividing the invariant grading by $N$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:six-factor-universality}]
For $M=1$, use $N=4$ and $t=\frac12\sum_{j=1}^4e_j^{\otimes6}$.
Assume $M\ge2$.  Partition $[M]$ into blocks $J_i$ of size $a_i$
and choose $r_i\in J_i$.  Construct $2M$ binary words $p_j,n_j$
with $d=2M-s+1$ positions.  The positions are $b$, all $\alpha_j$,
and $\beta_j$ for $j\in J_i\setminus\{r_i\}$, with entries
\[
\begin{array}{c|cc}
&p_\ell&n_\ell\\\hline
b&1&0\\
\alpha_j&\mathbf1_{\ell\ne j}&\mathbf1_{\ell=j}\\
\beta_j&\mathbf1_{\ell\ne j}&\mathbf1_{\ell=r_i}.
\end{array}
\]
Let $A$ have one row for each position and each of its two letters,
and one column for each word.  Every row has exactly $M$ ones.
Writing the word populations as $x_j,y_j$, the equations
$A(x,y)=k\mathbf1$ are equivalent to
\[
 x_j=y_j=t_i\quad(j\in J_i),\qquad
 k=\sum_i a_it_i,
 \qquad t_i\in\mathbb R_{\ge0}.
\]
The equivalence holds over the integers as well: position $b$ gives
$\sum x_j=\sum y_j=k$, the $\alpha$-positions give $x_j=y_j$,
and the $\beta$-positions identify populations within each block.

For the lattice assertion, replace each pair of letter rows by its
sum and its one-row, remove duplicate sum rows, and put
$P=\sum_jx_j$.  Subtracting the $b$ one-row leaves
$\delta_j=y_j-x_j$ and
$\eta_j=y_{r_i}-x_j$ for nonrepresentatives.
Use the integral variables $t_i=x_{r_i}$, all $\delta_j$, and
$\xi_j=x_j-x_{r_i}$ for nonrepresentatives.  The differences give
an identity block of size $2M-s$; the remaining nonzero row reduces
to $\sum_i a_it_i$.  The nonzero Smith factors are therefore one,
since $\gcd(a_1,\ldots,a_s)=1$.  Thus the column lattice of $A$
is saturated.  Bezout's identity also gives an integer, possibly
signed, population at $k=1$.

Repeat position $b$ until the number $d'$ of positions satisfies
\[
 Q=2d'=4\left\lceil\sqrt{d/2}\right\rceil^2.
\]
This adds duplicate rows, changes neither the balance semigroup nor
the nonzero Smith factors, and makes $Q$ a perfect square.  Since
$d\ge2$ and $d\le2M$, one has $Q\le8d\le16M$.
Apply Lemma~\ref{lem:lift} to this matrix.
The resulting $M$-regular hypergraph has
\[
 N=M Q\le16M^2
\]
vertices in each of its three parts and $MN=M^2Q$ edges.
Its multiplicity semigroup is precisely $S$.  Its incidence lattice
is saturated by Lemma~\ref{lem:lift}; the integral transportation
construction, allowing signed entries, lifts the signed population
at $k=1$, so its lattice contains the all-ones marginal vector.

Identify the three vertex classes with $[N]$ and put
\[
 t_S=\frac1{M\sqrt Q}\sum_{(a,b,c)\in E(\mathcal H_A)}
    e_a\otimes e_a\otimes e_b\otimes e_b\otimes e_c\otimes e_c.
\]
The coefficient is rational and the squared norm is one.
Each vertex belongs to $M$ edges, so each diagonal marginal entry
is $M/(M^2Q)=1/N$.  Off-diagonal marginal entries vanish because
the second copy of the corresponding label is traced out.
Thus $t_S$ is critical.

Lemma~\ref{lem:positive} gives
$Nk\in E(t_S)$ exactly when the hypergraph has a nonnegative
integer edge population of degree $k$ at every vertex.  The balance
lemma gives $E(t_S)=NS$.
Acting by the center of any local $\mathrm{SL}_N$ factor realizes
every phase in $\mu_N$.  Conversely, if $gt_S=\lambda t_S$,
a nonvanishing invariant in each degree $Na_i$ gives
$\lambda^{Na_i}=1$.  Their gcd is $N$, so $\lambda\in\mu_N$.
This also proves the assertion for nonunitary stabilizer elements.
Duplicating the three incidence blocks to form six local factors is
a primitive embedding of the ambient incidence lattice, so it preserves saturation.

Finally, every point of the dense general-linear orbit is a scalar
multiple of a special-linear translate of $t_S$.  Restriction to
the scalar line therefore identifies its invariant coordinate ring
with the subalgebra of $\mathbb C[z]$ having the nonzero homogeneous
degrees $NS$.  In characteristic zero, taking invariants commutes
with the coordinate-ring quotient.  After rescaling the grading the
ring is $\mathbb C[z^S]$.  All data and restriction maps are defined
over $\mathbb Q$, which proves the stated rational form.
\end{proof}

\begin{researchquestion}\label{entry8}\label{orig188-8}
What is the least number of tensor factors for which every numerical semigroup occurs as the normalized nonvanishing spectrum of a critical tensor? Does imposing equal amplitudes change this minimum?
\end{researchquestion}

\section{Collective singlet measurements and entanglement monotones}
\label{sec:collective-singlets}

Let $n\ge2$, let $V=\mathbb C^n$, let $q\ge2$, and give every tensor product its
standard Hermitian inner product.  For $m\ge1$ let $Q_{n,m}$ be the
orthogonal projector onto the fixed space of $\mathrm{SU}(n)$ acting
on $V^{\otimes m}$.  Regrouping $m$ copies of a $q$-party state by
party gives the projector
\[
 P_{q,n,m}=Q_{n,m}^{\otimes q}.
\]
For an arbitrary, possibly unnormalized, vector $t\in V^{\otimes q}$
define
\[
 p_m(t)=\|P_{q,n,m}t^{\otimes m}\|^2,
 \qquad M_m(t)=p_m(t)^{1/m}.
\]
For a unit vector, $p_m$ is the probability that every party obtains
the singlet outcome in its two-outcome local projective measurement.
Here the singlet outcome includes the entire trivial isotypic
component, whose dimension can exceed one.  These measurements belong
to the singlet-projection hierarchy of Sugita~\cite{c188-Sugita2008};
the displayed normalization of $M_m$ is homogeneous of degree two.

\begin{theorem}[All-copy criterion and optimal invariant filtering]\label{entry9}\label{orig188-9}
\label{thm:quantum-optimal-filter}
Let $t$ be a unit $q$-party vector.  For every $m\ge1$ the following
conditions are equivalent:
\begin{enumerate}
\item $p_m(t)>0$;
\item some homogeneous $\mathrm{SL}_n^q$-invariant polynomial of
degree $m$ is nonzero at $t$;
\item there is a successful contraction $K$ with nonzero output on
$t^{\otimes m}$ such that
\[
 K\rho_m(g)=K\quad\text{for every }g\in\mathrm{SU}(n)^q,
 \qquad \rho_m(g)=\bigotimes_{i=1}^q g_i^{\otimes m}.
\]
\end{enumerate}
More precisely, among every finite or countable family of successful
Kraus operators satisfying
\[
 K_j\rho_m(g)=K_j,
 \qquad\sum_j K_j^*K_j\preceq I,
\]
the maximum total success probability is exactly $p_m(t)$.
The simultaneous local singlet projections attain the maximum.
In particular, this is also the optimum among adaptive local
protocols whose complete successful branch operators have the
displayed invariance.
\end{theorem}

\begin{proof}
Haar averaging gives
$P_{q,n,m}=\int\rho_m(g)\,dg$.
Consequently $K_j=K_jP_{q,n,m}$, so
\[
 \sum_jK_j^*K_j
 =P_{q,n,m}\left(\sum_jK_j^*K_j\right)P_{q,n,m}
 \preceq P_{q,n,m}.
\]
Evaluating on $t^{\otimes m}$ gives the upper bound.  The single
operator $P_{q,n,m}$ attains it and factors into local projectors.

Every homogeneous polynomial of degree $m$ is a linear functional
on $\operatorname{Sym}^m(V^{\otimes q})$.  Invariant functionals
are exactly the restrictions of invariant covectors on the full
$m$-fold tensor power: average any extension over the compact group.
Their common zero at $t$ is therefore equivalent to
$P_{q,n,m}t^{\otimes m}=0$.  Invariance under the compact group is
equivalent to invariance under its complexification
$\mathrm{SL}_n^q$.  This proves the equivalence.
\end{proof}

\begin{theorem}[Strong monotonicity]\label{entry10}\label{orig188-10}
\label{thm:quantum-monotone}
For every $m\ge1$, $M_m$ is a nonnegative continuous pure-state
entanglement monotone under local operations on the $n$-dimensional
parties, including classical communication.  If $m=nk$ and $A$ acts
on one party, then
\begin{equation}\label{eq:quantum-determinant-covariance}
 M_m((A\otimes I)t)=|\det A|^{2/n}M_m(t).
\end{equation}
If $n$ does not divide $m$, then $M_m$ vanishes identically.
\end{theorem}

\begin{proof}
The center of $\mathrm{SU}(n)$ proves $Q_{n,m}=0$ when
$n\nmid m$.  Suppose $m=nk$.  Complexifying the invariant projector
identity gives $Q_{n,m}g^{\otimes m}=Q_{n,m}$ for
$g\in\mathrm{SL}_n$.  Writing an invertible matrix as a scalar times
an element of $\mathrm{SL}_n$ yields
\[
 Q_{n,m}A^{\otimes m}=(\det A)^kQ_{n,m}.
\]
Both sides have polynomial entries in $A$, so the identity also
holds for singular $A$.  It proves
\eqref{eq:quantum-determinant-covariance}.

For one local measurement with Kraus operators $A_j$, assume
$\sum_j A_j^*A_j=I$.  Put $r_j=\|(A_j\otimes I)t\|^2$ and omit
zero-probability outcomes.  Since $M_m$ is homogeneous of degree two,
\begin{align*}
 \sum_j r_jM_m\left((A_j\otimes I)t/\sqrt{r_j}\right)
 &=M_m(t)\sum_j\det(A_j^*A_j)^{1/n}\\
 &\le M_m(t)\sum_j\frac{\operatorname{tr}(A_j^*A_j)}n
 =M_m(t).
\end{align*}
The inequality is arithmetic--geometric mean for the nonnegative
eigenvalues of $A_j^*A_j$.  Iteration proves the assertion for
finite-round protocols, and continuity gives the usual limiting
extension whenever the outcome ensemble converges.  A fully
separable vector has zero singlet component, so $M_m$ vanishes on
such vectors.  Local unitaries preserve it.
\end{proof}

\subsection{Positive canonical purifications}

Let $H=(\mathbb C^n)^{\otimes s}$ and let $D\succeq0$ be nonzero
on $H$.  Order the $2s$ factors of $\operatorname{vec}D$ in paired
order and put $t_D=\operatorname{vec}D/\|D\|_F$.  Write
$R_m=Q_{n,m}^{\otimes s}$ and
$A_m(D)=R_mD^{\otimes m}R_m$.  In the standard basis the projector
$Q_{n,m}$ has real entries.  This follows, for example, by writing
it as the central symmetric-group idempotent for the rectangle
$(k^n)$ when $m=nk$.

\begin{proposition}[Support and probability comparison]\label{entry11}\label{orig188-11}
\label{prop:quantum-positive-support}
For every $m\ge1$,
\begin{equation}\label{eq:quantum-positive-compression}
 p_m(t_D)=\frac{\operatorname{tr}(A_m(D)^2)}{\|D\|_F^{2m}}.
\end{equation}
This number is positive exactly when $R_m$ is nonzero on
$(\operatorname{im}D)^{\otimes m}$.  Thus the entire set of
successful copy numbers is constant on the relative interior of
each face of the positive semidefinite cone.

If $D,E\succeq0$ and $\alpha E\preceq D\preceq\beta E$ with
$0<\alpha\le\beta$, then
\begin{equation}\label{eq:quantum-positive-comparison}
 \left(\alpha\frac{\|E\|_F}{\|D\|_F}\right)^{2m}p_m(t_E)
 \le p_m(t_D)\le
 \left(\beta\frac{\|E\|_F}{\|D\|_F}\right)^{2m}p_m(t_E).
\end{equation}
\end{proposition}

\begin{proof}
Vectorization turns the two projector copies into the compression
$A_m(D)$, whose squared Hilbert--Schmidt norm is
$\operatorname{tr}(A_m(D)^2)$ because $A_m(D)$ is Hermitian.
This proves \eqref{eq:quantum-positive-compression}.
Positivity gives
$A_m(D)=R_m(D^{\otimes m})^{1/2}(D^{\otimes m})^{1/2}R_m$.
It vanishes precisely when $R_m$ annihilates the image of
$D^{\otimes m}$, proving the support criterion.

Tensoring positive inequalities and then compressing gives
$\alpha^m A_m(E)\preceq A_m(D)\preceq\beta^m A_m(E)$.
If $0\preceq X\preceq Y$, then
\[
 \operatorname{tr}(Y^2-X^2)
 =\operatorname{tr}((Y-X)Y)+\operatorname{tr}(X(Y-X))\ge0.
\]
The comparison follows after dividing by the normalization factors.
Two positive operators with the same image are comparable with
positive finite constants on that image.
\end{proof}

\subsection{Exact balance criterion and the first antisymmetric measurement}

Let $\mathcal H\subseteq[n]^s$ and choose $a_e>0$ with
$\sum_e a_e^2=1$.  Consider the $2s$-party state
\begin{equation}\label{eq:quantum-paired-state}
 t=\sum_{e=(e_1,\ldots,e_s)\in\mathcal H}
     a_e\,e_{e_1}\otimes e_{e_1}\otimes\cdots\otimes
                 e_{e_s}\otimes e_{e_s}.
\end{equation}
Let $B$ be the incidence matrix with rows indexed by a part and a
letter, and columns indexed by $\mathcal H$.

\begin{proposition}[Exact copy spectrum]\label{entry12}\label{orig188-12}
\label{prop:quantum-balance}
For the state \eqref{eq:quantum-paired-state},
\[
 p_m(t)>0
 \quad\Longleftrightarrow\quad
 m=nk\ \text{and}\ Bx=k\mathbf1
 \text{ for some }x\in\mathbb Z_{\ge0}^{\mathcal H}.
\]
If $\mathcal M(\mathcal H)$ denotes the perfect matchings, then
\begin{equation}\label{eq:quantum-first-probability}
 p_n(t)=\frac{1}{(n!)^{2s-2}}
       \left(\sum_{M\in\mathcal M(\mathcal H)}
                         \prod_{e\in M}a_e\right)^2.
\end{equation}
In particular the denominator for six parties is $(n!)^4$.
\end{proposition}

\begin{proof}
Use the diagonal positive operator
$D=\sum_e a_e|e\rangle\langle e|$ in
\eqref{eq:quantum-positive-compression}.  Its tensor power is a
positive sum of rank-one coordinate projectors indexed by ordered
lists of edges.  Its compression is nonzero precisely when some
such list has nonzero projection under $R_m$.

Diagonal special-unitary matrices force a local coordinate word to
contain each letter equally often, so $m=nk$ and the list must have
population $Bx=k\mathbf1$.  Conversely, any word with $k$ copies
of each letter can be reordered into $k$ blocks, each containing
every letter once.  Contracting each block against the determinant
tensor gives a nonzero invariant covector on that word.  Hence its
invariant projection is nonzero.  Positivity of the compressed sum
prevents cancellation between different lists.

For $m=n$, the local singlet is
$(n!)^{-1/2}\sum_{\sigma\in S_n}\operatorname{sgn}(\sigma)
e_{\sigma(1)}\otimes\cdots\otimes e_{\sigma(n)}$.
The two identical words in each paired factor have identical signs,
so their product is one.  Every ordered perfect matching contributes
$(n!)^{-s}\prod_{e\in M}a_e$, and each matching has $n!$ orderings.
Squaring the resulting amplitude proves
\eqref{eq:quantum-first-probability}.
\end{proof}

If $Bw=\mathbf1$ and every $w_e>0$, then
$a_e=\sqrt{w_e/n}$ makes \eqref{eq:quantum-paired-state} a critical
unit vector: each one-party marginal is $I_n/n$.  Every strictly
positive point of this balance polytope gives the same copy
spectrum.  This gives an entire family of critical states on the fixed support.  In particular, the prescribed zeros persist throughout
that family.

\begin{proposition}[Capacity of the critical representatives]\label{entry13}\label{orig188-13}
\label{prop:quantum-capacity}
Every critical unit vector $t$ satisfies
\[
 \operatorname{cap}(t):=
 \inf_{g\in\mathrm{SL}_n^q}\|gt\|^2=1.
\]
\end{proposition}

\begin{proof}
Take polar decompositions on the local factors.  After discarding
unitary factors, $g$ acts as $e^H$ where
$H=\sum_i I\otimes\cdots\otimes H_i\otimes\cdots\otimes I$
and every $H_i$ is traceless Hermitian.  Criticality gives
$\langle t,Ht\rangle=\sum_i\operatorname{tr}(H_i)/n=0$.
The spectral theorem and Jensen's inequality give
$\|e^Ht\|^2=\langle t,e^{2H}t\rangle\ge
e^{2\langle t,Ht\rangle}=1$.  The identity attains equality.
\end{proof}

\begin{researchquestion}\label{entry14}\label{orig188-14}
Which asymptotic rates of convergence to maximal entanglement are compatible with a fixed activation semigroup and maximally mixed local marginals?
\end{researchquestion}

\section{Exponential absence in every local dimension}
\label{sec:quantum-every-dimension}

Let $F_0=0$, $F_1=1$, and $F_{j+2}=F_{j+1}+F_j$.

\begin{theorem}[Every local dimension]\label{entry15}\label{orig188-15}
\label{thm:quantum-all-dimension}
For every integer $n\ge12$, put
$L=\lfloor(n+3)/5\rfloor$.  There is an explicit critical unit
vector $t_n\in(\mathbb R^n)^{\otimes6}$ with positive nonzero
coordinates and rational squared coordinates such that
\begin{equation}\label{eq:quantum-fibonacci-spectrum}
 \{0\}\cup\{m\ge1:p_m(t_n)>0\}
       =n\langle F_L,F_{L+1}\rangle.
\end{equation}
It has exactly $n+8L-6<13n/5$ nonzero coordinates and a sparse
description of $O(n^2)$ bits.  Its first successful copy number is
\[
 m_{\min}=nF_L=\Theta(n\varphi^{n/5}),
 \qquad\varphi=(1+\sqrt5)/2,
\]
and its normalized conductor is
$(F_L-1)(F_{L+1}-1)=\Theta(\varphi^{2n/5})$.
Its full complex projective stabilizer phase group is $\mu_n$.
Its support incidence lattice is saturated and contains the
all-ones marginal vector.

Consequently, for every $n\ge12$ there is a critical state of
capacity one for which every $\mathrm{SL}_n^6$-invariant polynomial
of positive degree less than $nF_L$ vanishes, and every
singlet-projection monotone $M_m$ in that range vanishes.
\end{theorem}

\begin{proof}
Start with nonnegative variables $x_0,\ldots,x_L$ and
$z_0,\ldots,z_{L-2}$ and the equations
\begin{align*}
 x_j+x_{j+1}+z_j&=k,&x_{j+2}+z_j&=k
                         &&(0\le j\le L-2),\\
 x_{L-1}+x_L&=k.
\end{align*}
Their difference gives $x_{j+2}=x_j+x_{j+1}$, and hence
\[
 k=F_Lx_0+F_{L+1}x_1.
\]
Conversely this recurrence and the displayed value of $k$ give
$z_j=k-x_{j+2}\ge0$ whenever $x_0,x_1\ge0$.  The same equivalence
holds for integer populations.  The exact multiplicity semigroup
of this zero--one balance system is therefore
$\langle F_L,F_{L+1}\rangle$.

Apply the tripartite balance construction as follows.  For each
row $R$ of the system, of degree $d_R$, and each incidence
$o=(R,u)$, introduce the three-part edge
\[
 X_o=(a_R,b_o,c_{\operatorname{prev}(o)}),
\]
where predecessor is taken in a cyclic ordering of the occurrences
of variable $u$.  Also introduce
$Y_{o,j}=(a_{R,j},b_o,c_o)$ for $1\le j<d_R$.
The equations at $b_o$ and $c_o$ identify the $X$-coordinates
around each occurrence cycle.  The remaining $Y$-coordinates form
a transportation table with column sums $k-x_u$ and $d_R-1$ row
sums equal to $k$.  Such tables exist over the nonnegative reals
and, for integral margins, over the nonnegative integers.  Thus
the tripartite hypergraph has precisely the same multiplicity
semigroup.

There are $L-1$ rows of degree three and $L$ rows of degree two.
Each of the three vertex classes therefore has
$n_0=3(L-1)+2L=5L-3$ vertices.  The number of edges is
$9(L-1)+4L=13L-9$.  A strictly positive balance at $k=1$ is
\[
 x_j=\frac{F_{j+1}}{F_{L+2}},
 \qquad z_j=1-\frac{F_{j+3}}{F_{L+2}}.
\]
Give an $X$-edge the weight of its original variable and give
$Y_{(R,u),j}$ the weight $(1-x_u)/(d_R-1)$, with the same formula
using $z$ when $u$ is a $z$-variable.  All weights are strictly
positive and all vertex sums are one.

Now put $r=n-n_0$, so $0\le r\le4$, and adjoin $r$ isolated
edges, each on three new vertices, one in each part.  Give every
new edge weight one.  In any balanced population its multiplicity
must be $k$, so this padding preserves the exact multiplicity
semigroup.  Apply Proposition~\ref{prop:quantum-balance} with
amplitudes $\sqrt{w_e/n}$.  It proves
\eqref{eq:quantum-fibonacci-spectrum} and criticality.  The edge
count becomes $13L-9+r=n+8L-6<13n/5$.

The recurrence equations have unit pivots eliminating all variables
except $x_0,x_1$, and the last remaining row is
$(F_L,F_{L+1})$.  Consecutive Fibonacci numbers are coprime, so the
column lattice of the original balance matrix is saturated and
admits a signed population at $k=1$.  To see that the tripartite
lift preserves saturation, present its cokernel by vertex symbols.
The $Y$-relations identify all $a_{R,j}$ with a free symbol $f_R$
and eliminate $c_o=-f_R-b_o$.  With
$d_R'=a_R-f_R$ and $b_o'=b_o+f_R$, the $X$-relations become
$b_o'-b_{\operatorname{prev}(o)}'+d_R'=0$.
Eliminating around each occurrence cycle leaves exactly the
original column relations, one free generator per original
variable, and the free $f_R$.  Its cokernel is therefore the
original cokernel direct sum a free abelian group.  Signed
transportation tables lift the signed $k=1$ population.
Each padded edge adds a primitive copy of $\mathbb Z$ inside
$\mathbb Z^3$ and hence a free cokernel of rank two.
Duplicating the three local rows to produce six factors is also a
primitive embedding.  This proves the lattice assertions.

The local center supplies every phase in $\mu_n$.  If
$gt_n=\lambda t_n$ for $g\in\mathrm{SL}_n^6$, nonzero
invariants of degrees $nF_L$ and $nF_{L+1}$ imply
$\lambda^{nF_L}=\lambda^{nF_{L+1}}=1$, whence $\lambda^n=1$.
This proves the full complex phase assertion.

The smallest positive element of $\langle F_L,F_{L+1}\rangle$
is $F_L$.  The conductor of $\langle a,b\rangle$ for coprime
$a,b$ is $(a-1)(b-1)$; this follows by taking the least
representative $jb$ of each residue modulo $a$, $0\le j<a$.
Binet's formula and $L=n/5+O(1)$ give the stated estimates.
All numerators and denominators in the weights have $O(L)$ bits,
and there are $O(n)$ edges, proving the description bound.
The final assertions follow from
Theorem~\ref{thm:quantum-optimal-filter} and
Proposition~\ref{prop:quantum-capacity}.
\end{proof}

\begin{corollary}[Prescribed singlet and entanglement-monotone spectra]\label{entry16}\label{orig188-16}
\label{cor:quantum-prescribed-spectrum}
Let $S=\langle a_1,\ldots,a_s\rangle$ be a numerical semigroup and
let $L=\sum_i(\lfloor\log_2a_i\rfloor+1)$.  The binary construction
of Theorem~\ref{thm:binary} gives an integer $N\le14L$ such that,
for every $n\ge N$, there is a critical six-party unit state $t$
with fewer than $3n$ positive coordinates satisfying
\[
 \{0\}\cup\{m:p_m(t)>0\}
 =\{0\}\cup\{m:M_m(t)>0\}=nS.
\]
The same set is the exact set of copy numbers at which an invariant
Kraus filter can succeed.  The state has capacity one, saturated
support incidence lattice, and full complex phase group $\mu_n$.
For $n=N$, its exact sparse description has $O(L^2)$ bits when
coordinates are specified as positive square roots of rational
numbers.  The field generated by these square roots may depend
on $S$.

These equalities persist for every positive choice of balanced
edge weights on the constructed support.  They also persist for
every positive canonical purification with the same operator
image, whether or not that purification is critical.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:binary}, whose positive balance realization
has invariant-degree semigroup $NS$ and fewer than $3N$ edges.
Theorem~\ref{thm:quantum-optimal-filter} identifies its degrees
with its successful measurements and filters.  To reach $n>N$,
adjoin $n-N$ isolated tripartite edges of weight one and use the
normalization $a_e=\sqrt{w_e/n}$.  Each new edge must have
population $k$ in a balanced integer population, so the exact
normalized semigroup remains $S$.  The support count is at most
$3N-1+(n-N)<3n$.  Each padded incidence column is primitive and
adds a free cokernel, so saturation and the signed all-ones
population persist.  The phase proof uses the coprime degrees
$na_i$.  Criticality follows from the vertex balance equations,
and Proposition~\ref{prop:quantum-capacity} proves capacity one.
The last two assertions follow from
Propositions~\ref{prop:quantum-balance} and
\ref{prop:quantum-positive-support}.
\end{proof}

For example, $S=\langle2,2g+1\rangle$ gives, in local dimension
$N=O(\log(g+1))$, a critical state for which every even normalized
copy number succeeds, while the first successful odd normalized
copy number is exactly $2g+1$.  The parameter $g$ can be arbitrarily
large.  This describes the entire zero pattern of the singlet
hierarchy while retaining maximal one-party mixedness and capacity
one.

\begin{proposition}[Convergence of the singlet hierarchy]\label{entry17}\label{orig188-17}
\label{prop:quantum-monotone-convergence}
Let $t$ be the positive paired state associated with a tripartite
hypergraph on $n$ vertices per part and $e$ edges.  Suppose its
balance weights $w_e$ are strictly positive and its normalized
copy spectrum is a numerical semigroup.  Then there
are constants $C>0$ and $k_0$, depending on this state, such that
\[
 p_{nk}(t)\ge C(nk)^{-\Gamma}\quad(k\ge k_0),
 \qquad \Gamma=3n(n-1)+(e-1)/2.
\]
In particular,
\[
 \lim_{k\longrightarrow\infty}M_{nk}(t)=1.
\]
The conclusion applies to every binary semigroup realization and
every all-dimension Fibonacci state constructed above.
For a fixed support, the constants $C$ and $k_0$ can be chosen
uniformly when the balance weights range over a compact subset
of the strictly positive balance polytope.
\end{proposition}

\begin{proof}
Put $m=nk$.  The diagonal entry of $Q_{n,m}$ at any coordinate
word with $k$ occurrences of each letter is
\[
 d_n(m)=\prod_{j=0}^{n-1}\frac{j!\,k!}{(k+j)!}.
\]
Indeed permutation symmetry makes this diagonal entry constant;
there are $m!/(k!)^n$ such words, and the rectangular hook-length
formula gives invariant-space dimension
$m!\prod_{j=0}^{n-1}j!/(k+j)!$.  All other diagonal entries vanish.
In particular $d_n(nk)\ge c_n k^{-n(n-1)/2}$ for a constant
$c_n>0$ and every $k\ge1$.

Expand the positive compression identity in the coordinate basis.
Keeping only its diagonal summands gives
\[
 p_m(t)\ge d_n(m)^6\,\mathbb P(BX=k\mathbf1),
\]
where $X$ is the population vector of $m$ independent edge draws
with probabilities $b_e=w_e/n$.  These probabilities are strictly
positive and sum to one.

Two consecutive feasible degrees give, by subtraction, a signed
integer vector $z$ with $Bz=\mathbf1$.  Since $B$ is integral,
its real kernel has a basis $v_1,\ldots,v_d$ of integer vectors,
obtained by clearing denominators in a rational kernel basis.
Write
\[
 k(w-z)=\sum_{j=1}^d c_j(k)v_j,
 \qquad
 x=kz+\sum_{j=1}^d\lfloor c_j(k)\rceil v_j,
\]
where $\lfloor\cdot\rceil$ denotes rounding to a nearest integer.
Then $x$ is integral, $Bx=k\mathbf1$, and
\[
 \|x-kw\|_\infty\le\tfrac12\sum_{j=1}^d\|v_j\|_\infty.
\]
Strict positivity of $w$ makes $x$ nonnegative for all sufficiently
large $k$.  Thus $x_e-mb_e$ is bounded independently of $k$;
the weights themselves need not be rational.
Stirling's formula, applied to this single multinomial population,
gives
\[
 \mathbb P(X=x)=\frac{m!}{\prod_e x_e!}\prod_e b_e^{x_e}
       \ge C_t m^{-(e-1)/2}
\]
for all sufficiently large $k$.  Combining the two bounds
proves the stated exponent.  Since $p_m(t)\le1$ for unit vectors,
taking $m$th roots proves the limit.
On a fixed support the kernel-rounding bound is fixed.  A compact
set of strictly positive balances has a common positive lower
bound on all edge weights, so both the nonnegativity threshold
and the constants in Stirling's estimate can be chosen uniformly.
\end{proof}

\subsection{Four-party positive purifications}

For comparison, let $D\succeq0$ act on
$\mathbb C^n\otimes\mathbb C^n$, with $n\ge2$, and identify
$W=\operatorname{im}D$ with a subspace of $n\times n$ matrices.
The support criterion gives, for every $k\ge1$,
\[
 p_{nk}(t_D)>0\quad\Longleftrightarrow\quad
 W\otimes\operatorname{Mat}_{k,k}\text{ contains an invertible
 matrix}.
\]
Indeed the multilinear invariant criterion on tuples from $W$,
after polarization, is precisely the determinant spanning theorem
for matrix semi-invariants.  Derksen and Makam's blow-up theorem
\cite[Theorem~1.8 and Proposition~2.10]{c188-DerksenMakam2017} then gives
\[
 p_{nk}(t_D)>0\quad\text{for every }k\ge n-1
\]
whenever $t_D$ is outside the null cone.  Critical $t_D$ satisfies
this hypothesis by Proposition~\ref{prop:quantum-capacity}.
Thus the four-party positive-purification class has a quadratic
bound on the first successful copy number and a linear bound on
the normalized conductor.  The six-party states of
Theorem~\ref{thm:quantum-all-dimension} have exponential first
copy numbers and conductors in every sufficiently large local
dimension.

\section{NP-completeness with only the first degree undecided}
\label{sec:one-gap-np}

\begin{theorem}\label{entry18}\label{orig188-18}\label{thm:one-gap-np}
Let $K=\mathbb Q(\sqrt2,\sqrt3,\sqrt5)$.  It is NP-complete to decide
whether a homogeneous degree-$N$ invariant is nonzero at a sparsely
specified tensor $t\in(K^N)^{\otimes6}$, under the following promises:
$t$ is a critical unit tensor with positive nonzero coordinates, it is
the vectorization of a positive diagonal operator on
$(\mathbb C^N)^{\otimes3}$, it has fewer than $4N$ nonzero coordinates,
its full complex phase group is $\mu_N$, and
\[
 E(t)\in\{N\mathbb N_0,\ N\langle2,3\rangle\}.
\]
In particular every degree $Nk$ with $k\ge2$ occurs for every input.
Equivalently, it is NP-complete to decide whether the invariant quotient
of the general-linear orbit closure is normal, smooth, or seminormal,
under the promise that its coordinate ring, after regrading, is either
$K[z]$ or $K[z^2,z^3]$.
The same degree-$N$ decision is NP-complete for positivity of the first
local singlet-projection probability and of its associated entanglement
monotone.
\end{theorem}

\begin{proof}
Perfect matching is NP-complete for tripartite three-uniform hypergraphs
in which every vertex has degree three
\cite[Theorem~10]{c188-BercziBernathVizer2016}.  Let such a hypergraph have
$n$ vertices in each part and incidence matrix $A_0$.  Its multiplicity
semigroup
\[
 S_0=\{k\in\mathbb N_0:A_0x=k\mathbf1,\ x\in\mathbb N_0^{E}\}
\]
contains $3$, by the all-ones edge population, and contains $1$ exactly
when the hypergraph has a perfect matching.

We first specify two constant zero--one balance matrices.  For $a=2,3$,
take variables $u_j,v_j$ for $1\le j\le a$ and put
$P=\sum_j u_j$, $Q=\sum_j v_j$.  The equations defining $A_a$ at
multiplicity $t$ are
\begin{align*}
 P&=t,&Q&=t,\\
 P-u_j+v_j&=t,&Q-v_j+u_j&=t&& (1\le j\le a),\\
 P-u_j+v_1&=t,&Q-v_1+u_j&=t&& (2\le j\le a).
\end{align*}
Every displayed left side is the sum of $a$ distinct variables; thus
$A_a$ is zero--one with $2a$ columns and $4a$ rows of degree $a$.
The equations force every $u_j,v_j$ to have one common value $r$, with
$t=ar$, and conversely these values solve the equations.  Its nonnegative
integer multiplicity semigroup is therefore $a\mathbb N_0$.

Use disjoint variable sets $x^{(b)}$ for $A_b$, $b\in\{0,2,3\}$,
and introduce nonnegative variables $t_b,z_b$.  Form the combined
zero--one balance system
\begin{align*}
 A_bx^{(b)}+z_b\mathbf1&=k\mathbf1&& (b=0,2,3),\\
 t_b+z_b&=k&& (b=0,2,3),\\
 t_0+t_2+t_3&=k.
\end{align*}
For integer populations this is equivalent to
$t_0\in S_0$, $t_2\in2\mathbb N_0$, $t_3\in3\mathbb N_0$, and
$k=t_0+t_2+t_3$.  Its semigroup is consequently
\[
 S_0+2\mathbb N_0+3\mathbb N_0
 =\begin{cases}
 \mathbb N_0,&1\in S_0,\\
 \langle2,3\rangle,&1\notin S_0.
 \end{cases}
\]
Indeed the sum always contains every integer at least two; at $k=1$,
nonnegativity forces $t_2=t_3=0$.

At $k=1$ the combined system has the strict positive rational point
\[
 t_b=\tfrac13,\quad z_b=\tfrac23,\quad
 x^{(0)}_e=x^{(3)}_u=\tfrac19,\quad x^{(2)}_u=\tfrac16.
\]
Apply the tripartite balance lift of Lemma~\ref{lem:lift}.  There are
$3n+12$ original rows of degree four, eight of degree three from $A_2$,
three of degree two, and the final row of degree three.  Thus the lifted
hypergraph has
\[
 N_0=12n+81\quad\text{vertices in each part},\qquad
 e_0=48n+285=4N_0-39\quad\text{edges}.
\]
For an occurrence of a variable with value $x_u$ in a row of degree $d$,
give its $X$-edge weight $x_u$ and each auxiliary $Y$-edge weight
$(1-x_u)/(d-1)$.  These positive weights balance every vertex at one,
and they all belong to the fixed set
\[
 \left\{\frac19,\frac16,\frac13,\frac23,
               \frac5{12},\frac8{27}\right\}.
\]

Pad each part to the square $N=\lceil\sqrt{N_0}\rceil^2$ by adding
disjoint singleton edges, each on three new vertices and with weight
one.  In any balanced integer population a new edge has multiplicity
$k$, so this padding preserves the multiplicity semigroup.  The number
of edges becomes $e_0+(N-N_0)=N+3N_0-39<4N$.
Define
\[
 t=\sum_{e=(a,b,c)}\sqrt{w_e/N}\,
 e_a\otimes e_a\otimes e_b\otimes e_b\otimes e_c\otimes e_c.
\]
The positive balance criterion proves criticality, unit norm, and
$E(t)=NS$.  Since $\sqrt N$ is an integer and the square roots of the
six displayed weights lie in $K$, every coordinate belongs to $K$.
Each coefficient has $O(\log N)$ bits in the fixed basis
$1,\sqrt2,\sqrt3,\sqrt5,\sqrt6,\sqrt{10},\sqrt{15},\sqrt{30}$.
The entire construction is polynomial-time.

Both degrees $2N$ and $3N$ always occur.  Hence every stabilizer phase
$\lambda$ satisfies $\lambda^{2N}=\lambda^{3N}=1$, and therefore
$\lambda^N=1$.  The local centers give every phase in $\mu_N$.
This proves all the promises and the many-one reduction.
Membership in NP follows because a certificate at degree $N$ is a list
of $N$ supported triples covering each vertex once.  The exact balance
criterion verifies that this is equivalent to invariant nonvanishing.

Restriction to the scalar line identifies the invariant quotient ring
with $K[z^S]$.  Thus the only possibilities are the affine line and the
ordinary cusp.  The line is normal and smooth.  The cusp is singular
and nonnormal, and it is not seminormal: in its fraction field $z^2,z^3$
belong to the ring while $z$ does not.  This proves the quotient decisions.
The singlet probability and monotone decisions follow from their exact
equivalence with invariant nonvanishing.
\end{proof}

\section{The complexity of the last missing invariant degree}
\label{sec:conductor-complexity}

We use an exact sparse input model.  The input consists of a simple
tripartite hypergraph $\mathcal H\subseteq[N]^3$ and positive rational
weights $w_e$ satisfying $Bw=\mathbf1$, where $B$ is its incidence
matrix.  It specifies the critical six-party tensor
\[
 t_{\mathcal H,w}=\sum_{e=(a,b,c)}\sqrt{w_e/N}\,
 e_a\otimes e_a\otimes e_b\otimes e_b\otimes e_c\otimes e_c.
\]
The positive square roots are part of the exact encoding; a primitive
element for the field they generate is unnecessary.  We impose the
additional promise that the column lattice of $B$ is saturated and
contains $\mathbf1$.  Write
\[
 S_{\mathcal H}=\{k\in\mathbb N_0:Bx=k\mathbf1
                    \text{ for some }x\in\mathbb N_0^{E(\mathcal H)}\}.
\]
The previous balance criterion identifies this semigroup with
$\{k:Nk\in E(t_{\mathcal H,w})\}$, independently of the positive weights.

\begin{theorem}\label{entry19}\label{orig188-19}\label{thm:conductor-complexity}
Given an input of the preceding form and a positive integer $K$ in
binary, deciding whether
\begin{equation}\label{eq:late-missing}
 \text{there exists }k\ge K\text{ with }Nk\notin E(t_{\mathcal H,w})
\end{equation}
is $\Sigma_2^{\mathrm P}$-complete under polynomial-time many-one
reductions.  Equivalently, deciding whether every degree $Nk$ with
$k\ge K$ admits a nonzero invariant is $\Pi_2^{\mathrm P}$-complete.
Hardness already holds when $|E(\mathcal H)|<3N$, the sparse description
has polynomial bit length, every local marginal is $I_N/N$, the capacity
is one, and the full projective stabilizer phase group is $\mu_N$.
The same conclusions hold with invariant nonvanishing replaced by
positive singlet-projection probability or positive value of the
degree-$Nk$ singlet entanglement monotone.
\end{theorem}

We first give an elementary bound that makes the quantified search finite
with a polynomial number of bits.  This also proves the upper bound for
the full promised input class, rather than only for outputs of the
semigroup construction.

\begin{lemma}\label{entry20}\label{orig188-20}\label{lem:incidence-conductor-bound}
Let $B$ be a $d\times e$ zero--one matrix with no zero column.
Suppose that $Bw=\mathbf1$ for some strictly positive rational $w$,
and that $Bz=\mathbf1$ has an integral, possibly signed, solution.
Then $S_B=\{k\ge0:Bx=k\mathbf1,\ x\in\mathbb N_0^e\}$ is a numerical
semigroup.  It is generated by integers at most
\[
 R=(e+1)d!,
\]
and its conductor is at most $R^2$.
\end{lemma}

\begin{proof}
Consider the pointed rational cone
\[
 C=\{(x,k)\in\mathbb R_{\ge0}^{e+1}:[B\mid-\mathbf1](x,k)=0\}.
\]
An extreme ray has support of size at most $d+1$: the restriction of
the defining matrix to that support has a one-dimensional kernel.
Choose independent rows of that restriction and use the signed maximal
minors to give its primitive integral ray generator.  Each coordinate
has absolute value at most $d!$, by expansion of the determinant of a
matrix with entries of absolute value at most one.  If the support has
size one, the same bound follows from the generator being a unit vector.
Every nonzero point of $C$ has $k>0$, since $B$ has no zero column.

Every lattice point of $C$ is a sum of indecomposable nonzero lattice
points: repeatedly split a decomposable point and induct on its
$\ell_1$ norm.  Let $h$ be indecomposable.  By conic Carath\'eodory,
write $h=\sum_{i=1}^{\ell}\alpha_i v_i$, using at most $e+1$ primitive
integral extreme-ray generators and nonnegative coefficients.
If any $\alpha_i\ge1$, then $h-v_i$ is a nonnegative lattice point
of $C$, so indecomposability forces $h=v_i$.  Otherwise all
$\alpha_i<1$, and every coordinate of $h$, including its degree
coordinate, is at most $(e+1)d!$.  Projecting these indecomposables
to their degree coordinates proves the generator bound.

Clear denominators in $w$ to obtain $u\in\mathbb Z_{>0}^e$ and
$q\in\mathbb Z_{>0}$ with $Bu=q\mathbf1$.  If $Bz=\mathbf1$, then
$\ell u+z\ge0$ for sufficiently large integral $\ell$.  Hence
$q\in S_B$ and $\ell q+1\in S_B$, so the greatest common divisor
of $S_B$ is one.

For completeness, let $G\subseteq\{1,\ldots,R\}$ generate $S_B$
and put $a=\min G$.  The steps $g\bmod a$, $g\in G$, reach every
residue in $\mathbb Z/a\mathbb Z$, because $\gcd G=1$.  A path
from zero to a given residue can be chosen without repeated vertices,
and therefore uses at most $a-1$ steps.  It gives a representative
$s_r\in S_B$ of that residue with $s_r\le(a-1)R$.  Every integer
at least $(a-1)R$ is $s_r$ plus a nonnegative multiple of $a$.
Thus the conductor is at most $(a-1)R\le R^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:conductor-complexity}]
For the upper bound take $d=3N$, $e=|E(\mathcal H)|$ and the bound
$R$ from Lemma~\ref{lem:incidence-conductor-bound}.  Its binary length
is $O(N\log(N+1)+\log(e+1))$.  If a missing $k\ge K$ exists, one
exists in $[K,R^2]$.  Strict balance forces every vertex to occur in
an edge, so $e\ge N$ and this binary length is polynomial in the
sparse input length.  For fixed $k$, a representation $Bx=k\mathbf1$
has $0\le x_e\le k$ for every edge, and it is therefore an NP
certificate with polynomial bit length.  Statement~\eqref{eq:late-missing}
can consequently be expressed with a polynomial-size existential choice
of $k$, followed by a polynomial-size universal choice of the proposed
population $x$, and the polynomial-time test $Bx\ne k\mathbf1$.
It belongs to $\Sigma_2^{\mathrm P}$.

For hardness use Matsubara's theorem that, for positive coprime binary
integers $a_1,\ldots,a_s$, deciding whether their Frobenius number is
at least $K$ is $\Sigma_2^{\mathrm P}$-complete under many-one
reductions~\cite[Theorem~3]{c188-Matsubara2016}.  Apply Theorem~\ref{thm:binary} to
$S=\langle a_1,\ldots,a_s\rangle$.  The resulting hypergraph and
positive rational weights have polynomial encoding length and satisfy
every promise in the statement.  Its invariant-degree semigroup is
$NS$, so its missing normalized degrees are exactly the gaps of $S$.
In particular,
\[
 g(a_1,\ldots,a_s)\ge K
 \quad\Longleftrightarrow\quad
 \exists k\ge K:\ Nk\notin E(t_S).
\]
This is the required reduction.  Taking complements proves the
$\Pi_2^{\mathrm P}$ statement, and the exact singlet criterion gives
the operational and monotone formulations.
\end{proof}

The theorem concerns the exact eventual onset, measured in multiples of
the known period $N$.  All inputs are already critical and outside the
null cone.  The difficult datum is the last missing degree within this
known arithmetic progression.  If $c(t)$ denotes the least integer such
that $Nk\in E(t)$ for every $k\ge c(t)$, then the two decisions above
are respectively $c(t)>K$ and $c(t)\le K$.

\begin{researchquestion}\label{entry21}\label{orig188-21}
Among critical tensors without a pairing assumption, is the largest possible finite conductor bounded by a single exponential in the local dimension for fixed tensor order?
\end{researchquestion}

\section{Sharp exponential bounds and optimal cusp dimension}
\begin{proposition}\label{entry22}\label{orig188-22}\label{prop:sharp-exponential-conductor}
Let $\mathcal H\subseteq[N]^3$ have $e$ edges and a strictly positive
real balance $Bw=\mathbf1$, and suppose that $Bz=\mathbf1$ has
an integral signed solution.  Set
\[
 R_3=(e+1)3^{\lceil(3N-2)/2\rceil}.
\]
The multiplicity semigroup $S_{\mathcal H}$ is generated by integers
at most $R_3$ and has conductor at most $R_3^2$.  In particular,
\[
 c(S_{\mathcal H})
 \le (N^3+1)^2 3^{2\lceil(3N-2)/2\rceil}
 =\exp(O(N)).
\]
The first positive multiplicity is at most
$3^{\lceil(3N-2)/2\rceil}$.  This last assertion requires only a
positive real balance and does not require the signed integral solution.
\end{proposition}

\begin{proof}
Use the cone
$C=\{(x,k)\ge0:[B\mid-\mathbf1](x,k)=0\}$.
The rational affine system $Bw=\mathbf1$ has a rational particular
solution and a rational basis for its translation space.  Approximating
the coefficients of a strict positive real solution therefore gives a
strict positive rational solution with the same support.
The differences between the sums of the rows in its three parts give
two independent row relations.  Hence
$\operatorname{rank}[B\mid-\mathbf1]\le3N-2$.
Every nonzero point of $C$ has $k>0$.

Take a primitive integral extreme-ray generator with support of size
$r+1$.  Choose $r$ independent defining rows on this support.
The cofactor giving its $k$-coordinate is the determinant obtained by
deleting the column $-\mathbf1$.  The resulting square matrix consists
entirely of columns from $B$, each of which has at most three nonzero
entries, all equal to one.  Hadamard's inequality bounds the absolute
value of this determinant by $3^{r/2}$.  Dividing by the common divisor
of the cofactors to make the ray primitive only decreases this bound.
Since $r\le3N-2$, every primitive extreme ray has degree coordinate at
most $3^{(3N-2)/2}$.  Choosing any one of these rays proves the bound
on the first positive multiplicity, without using a signed unit population.

The conic Carath\'eodory argument of
Lemma~\ref{lem:incidence-conductor-bound} writes every indecomposable
integer point as a sum of fewer than one copy of each of at most
$e+1$ primitive rays, unless it is itself a primitive ray.  Its degree
is therefore at most $R_3$.  The gcd-one and residue-path parts of that
lemma give the conductor bound $R_3^2$.  Simplicity gives $e\le N^3$.
\end{proof}

\begin{corollary}\label{entry23}\label{orig188-23}\label{cor:optimal-exponential-scale}
Among the critical positive paired six-party tensors of local dimension
$N$ whose support lattice contains the all-ones vector, the worst-case
first nonzero invariant degree and the worst-case normalized conductor
both have growth $\exp(\Theta(N))$.
The same is true for the first successful collective singlet measurement
and its last missing normalized copy number.
\end{corollary}

\begin{proof}
The preceding proposition gives the upper bound for the conductor and
for the first positive multiplicity.  Multiplication of the latter by
$N$ preserves the upper bound $\exp(O(N))$ for the first invariant
degree.  The all-dimension Fibonacci family of
Theorem~\ref{thm:quantum-all-dimension} has first degree
$NF_{\lfloor(N+3)/5\rfloor}=\exp(\Omega(N))$ and normalized conductor
\[
 (F_{\lfloor(N+3)/5\rfloor}-1)
 (F_{\lfloor(N+3)/5\rfloor+1}-1)=\exp(\Omega(N)).
\]
Its lattice is saturated and contains the all-ones vector, so it belongs
to the stated class in every $N\ge12$.
\end{proof}

\begin{corollary}\label{entry24}\label{orig188-24}\label{cor:optimal-logarithmic-cusp}
The minimum local dimension needed to realize
$\mathbb C[z^2,z^{2g+1}]$ as the invariant quotient of a critical positive
paired six-party tensor whose support lattice contains the all-ones
vector is $\Theta(\log(g+1))$.
\end{corollary}

\begin{proof}
The binary realization with generators $2,2g+1$ gives the upper bound.
The quotient has conductor $2g$, so
Proposition~\ref{prop:sharp-exponential-conductor} gives
$2g\le\exp(O(N))$ for every realization in this class.  This is the
matching lower bound.
\end{proof}
\section{Exponentially many generators in a one-dimensional quotient}
\label{sec:exponential-embedding-dimension}

\begin{theorem}\label{entry25}\label{orig188-25}\label{thm:exponential-embedding-dimension}
For every integer $a\ge2$, there is a polynomial-time construction from
the binary integer $a$ of a critical unit tensor with six factors, positive
nonzero coordinates, rational squared coordinates, and local dimension
\[
 N\le28\lfloor\log_2a\rfloor+7,
\]
such that
\[
 E(t_a)=N\bigl(\{0\}\cup\{k\ge a\}\bigr).
\]
Its support has fewer than $3N$ elements, its exact sparse description has
$O((\log a)^2)$ bits, its support incidence lattice is saturated and
contains the all-ones vector, and its full complex phase group is $\mu_N$.
The invariant quotient of its general-linear orbit closure has coordinate
ring
\[
 R_a=\mathbb C[z^a,z^{a+1},\ldots,z^{2a-1}].
\]
At its singular point this curve has embedding dimension $a$, conductor
$a$, and normalization defect $a-1$.  Every set of algebra generators
of $R_a$, including nonhomogeneous sets, has at least $a$ elements.
Consequently the ambient invariant algebra
$\mathbb C[(\mathbb C^N)^{\otimes6}]^{\mathrm{SL}_N^6}$ also requires
at least $a$ algebra generators.
\end{theorem}

\begin{proof}
Use the binary copy and addition gates to compute $p=at$ and
$b=(a-1)t$ from one nonnegative input $t$.  The two coefficient circuits
may share their input; all other outputs and slacks are fresh.  For
$a=2$, the second circuit has no gates and $b=t$.
Introduce nonnegative variables $r,h,u$ and the three terminal rows
\[
 r+h+u=k,\qquad b+u=k,\qquad p+r=k.
\]
These rows are zero--one with degrees three, two, and two.
The complete system is equivalent to
\[
 p=at,\qquad b=(a-1)t,\qquad r+h=(a-1)t,
 \qquad k=at+r.
\]
For any nonnegative integers $t,r,h$ satisfying these identities, all
coefficient-circuit intermediates are at most $at\le k$ and all gate
slacks are nonnegative; also $u=k-b=t+r\ge0$.  Thus the equivalence
holds for nonnegative integer populations in both directions.

If $t=0$, then $r=h=k=0$.  For a positive integer $t$, the possible
degrees form exactly the interval
\[
 at\le k\le(2a-1)t.
\]
The intervals for successive $t\ge1$ meet or are adjacent, because
$(2a-1)t+1\ge a(t+1)$ is equivalent to $(a-1)(t-1)\ge0$.
Their union is therefore every integer at least $a$.

At $k=1$ a strict positive rational solution is
\[
 t=\frac{2}{3a-1},\qquad r=h=\frac{a-1}{3a-1},\qquad
 u=\frac{a+1}{3a-1}.
\]
All coefficient-circuit intermediates are positive and at most
$p=2a/(3a-1)<1$; their complementary slacks are also strictly between
zero and one.  The same is true of the displayed terminal variables.

For the cokernel, eliminate the fresh outputs and slacks of the two
binary coefficient circuits using their unit pivots.  Eliminating $u$
from the first two terminal rows leaves, in variables $t,r,h$, the
matrix
\[
 \begin{pmatrix}-(a-1)&1&1\\ a&1&0\end{pmatrix}.
\]
Its minor in the last two columns is $-1$.  The complete balance
matrix therefore has trivial cokernel.  It also has an integral signed
population at $k=1$: take $t=0$, $r=1$, $h=-1$, $u=1$ and extend
through the coefficient circuits.

Let $C$ be the total number of copy gates and $A$ the total number of
addition gates in the two coefficient circuits.  Then
\[
 C=\lfloor\log_2a\rfloor+\lfloor\log_2(a-1)\rfloor,
 \qquad A\le2C.
\]
The tripartite lift has
\[
 N=4C+5A+7\le14C+7\le28\lfloor\log_2a\rfloor+7,
 \qquad e=8C+13A+17<3N.
\]
Lift the strict positive rational solution by the transportation formula
and use amplitudes $\sqrt{w_e/N}$.  All denominators of the rational
squares are at most $2N(3a-1)$, which proves the bit bound.  The balance,
phase, primitive lattice, and scalar-line quotient arguments used earlier
give every tensor assertion.  The degrees $Na$ and $N(a+1)$ occur and
are coprime after dividing by $N$, which fixes the phase group exactly.

The gaps of the semigroup are $1,\ldots,a-1$, proving the conductor
and normalization-defect statements.  Let
$\mathfrak m=(z^a,z^{a+1},\ldots,z^{2a-1})$ be the maximal ideal
at the singular point.  Its quotient $\mathfrak m/\mathfrak m^2$ has
the $a$ independent classes of these monomials as a basis, since every
product of two positive-degree elements has degree at least $2a$ and
every monomial of degree at least $2a$ is such a product.
Hence the embedding dimension is $a$.  If any algebra generating set
of $R_a$ is given, subtracting its values at this point gives a spanning
set of $\mathfrak m/\mathfrak m^2$.  There must therefore be at least
$a$ generators.  Finally, the quotient map from the ambient polynomial
ring to the orbit-closure coordinate ring is surjective on invariants
in characteristic zero.  Any generating set of the ambient invariant
algebra consequently maps to a generating set of $R_a$.
\end{proof}

\begin{corollary}\label{entry26}\label{orig188-26}\label{cor:sharp-embedding-scale}
The worst-case embedding dimension of the invariant quotient among
critical positive paired six-party tensors of local dimension $N$ whose
support lattice contains the all-ones vector has growth
$\exp(\Theta(N))$.
\end{corollary}

\begin{proof}
The multiplicity semigroup is generated by integers at most $R_3$ of
Proposition~\ref{prop:sharp-exponential-conductor}, so its semigroup
ring has at most $R_3=\exp(O(N))$ monomial generators.
For the lower bound, take $a=2^j$ in the construction above.  The
coefficient circuits then have $C=2j-1$ and $A=3j-2$, including $j=1$,
so their local dimension is exactly $N_0=23j-7$.  Padding by isolated
edges preserves the normalized semigroup and all stated properties.
For each sufficiently large $N$, choose
$j=\lfloor(N+7)/23\rfloor$.  Then $N_0\le N$ and the padded quotient
has embedding dimension $2^j=\exp(\Omega(N))$.
\end{proof}

\section{Doubly exponential syzygies of tensor invariant algebras}
\label{sec:double-exponential-syzygies}

Put
\[
 V_N=(\mathbb C^N)^{\otimes6},\qquad
 G_N=\mathrm{SL}_N(\mathbb C)^6,\qquad
 A_N=\mathbb C[V_N]^{G_N},\qquad
 a_N=2^{\lfloor(N+7)/23\rfloor}.
\]
The preceding ordinary-semigroup construction supplies, for every
$N\ge16$, a $G_N$-stable closed subvariety of $V_N$ whose invariant
coordinate ring is
\[
 R_{a_N}=\mathbb C[z^{a_N},z^{a_N+1},\ldots,z^{2a_N-1}].
\]
Exactness of reductive invariants gives a surjective algebra map
$A_N\to R_{a_N}$.  All maps preserve the origin.

\begin{theorem}\label{entry27}\label{orig188-27}\label{thm:double-exponential-syzygies}
Let $N\ge16$, and let
\[
 P=\mathbb C[y_1,\ldots,y_m]\longrightarrow A_N
\]
be any surjective polynomial presentation.  Write $d_N=\dim A_N$.
Then $m\ge a_N$.  Every finite free resolution $F_\bullet$ of $A_N$
over $P$ satisfies
\[
 \operatorname{length}F_\bullet\ge m-d_N,\qquad
 \operatorname{rank}_P F_i\ge\binom{m-d_N}{i}\quad(0\le i\le m-d_N).
\]
Consequently
\[
 \sum_i\operatorname{rank}_P F_i\ge2^{m-d_N}
       \ge2^{\max\{0,a_N-N^6\}}.
\]
In particular, for every $N\ge2048$,
\[
 \operatorname{length}F_\bullet
       \ge2^{\lfloor(N+7)/23\rfloor-1},\qquad
 \sum_i\operatorname{rank}_P F_i
       \ge 2^{\,2^{\lfloor(N+7)/23\rfloor-1}}.
\]
The generators in the presentation need not be homogeneous or minimal.
The same lower bounds hold for the total Betti number of a minimal
homogeneous presentation.
\end{theorem}

\begin{proof}
At its origin, $R_a$ has maximal ideal
$\mathfrak m=(z^a,\ldots,z^{2a-1})$ and
$\dim_{\mathbb C}\mathfrak m/\mathfrak m^2=a$.  A surjection from
$m$ polynomial variables to $A_N$, followed by $A_N\to R_{a_N}$,
therefore gives $m\ge a_N$: subtract the values of the generators at
the origin and pass to cotangent spaces.

The kernel $I$ of $P\to A_N$ is prime because $A_N$ is a domain, and
$\operatorname{height}I=m-d_N$.  Localization at $I$ turns $A_N$
into the residue field of the regular local ring $P_I$, whose
dimension is $m-d_N$.  Its minimal free resolution is the Koszul
complex on a regular system of parameters, with ranks
$\binom{m-d_N}{i}$.  A localized free resolution has the same free
ranks as the original one.  Cancelling its invertible differential
entries produces the minimal resolution, so every original rank
is at least the corresponding binomial coefficient.  This proves
the individual rank and length bounds.  Summing gives the total.
The Krull dimension satisfies $d_N\le\dim V_N=N^6$.
For $N\ge2048$, one has
$N^6\le2^{\lfloor(N+7)/23\rfloor-1}=a_N/2$.
For example, $(N-39)/23-6\log_2N$ is positive at $2048$ and
increasing thereafter.  Thus $a_N-N^6\ge a_N/2$, proving the
last two bounds.
\end{proof}

\begin{corollary}\label{entry28}\label{orig188-28}\label{broad}
Put $b_N=a_N-N^6$. For any fixed $0<\delta<1/2$ and all sufficiently large $N$, every resolution in Theorem~\ref{thm:double-exponential-syzygies} has
\[
 \operatorname{rank}_P F_i\ge
 \frac{2^{b_N H_2(\delta)}}{b_N+1}
 \quad\text{for every }\delta b_N\le i\le(1-\delta)b_N,
\]
where $H_2$ denotes binary entropy in bits. The indices are independent of the presentation.
\end{corollary}
\begin{proof}
Since $m-d_N\ge b_N$, the rank is at least $\binom{b_N}i$. The mass at $i$ of a binomial law with parameters $b_N,i/b_N$ is maximal, hence at least $1/(b_N+1)$. Isolating its binomial coefficient gives the bound.
\end{proof}

\begin{remark}
The lower bound concerns the full ambient tensor invariant algebra.
The nonnormal curve quotient supplies its cotangent-space lower
bound; localization at the generic point transfers that lower bound to every
polynomial presentation of the ambient algebra.  The assertion is
about the ranks of an explicit free resolution.  It imposes no lower
bound on a succinct representation of that resolution by a circuit.
\end{remark}

\subsection{The complete Betti numbers of the curve quotients}

\begin{proposition}\label{entry29}\label{orig188-29}\label{prop:ordinary-curve-betti}
Let $a\ge2$, let
$P_a=\mathbb C[y_0,\ldots,y_{a-1}]$, and let
$P_a\to R_a$ send $y_j$ to $z^{a+j}$.
Then
\[
 \beta_0^{P_a}(R_a)=1,\qquad
 \beta_i^{P_a}(R_a)=i\binom a{i+1}\quad(1\le i\le a-1),
\]
and all higher Betti numbers vanish.  In particular,
\[
 \sum_i\beta_i^{P_a}(R_a)=(a-2)2^{a-1}+2.
\]
The formulas hold for total graded Betti numbers with
$\deg y_j=a+j$, as well as after localization at the origin.
\end{proposition}

\begin{proof}
The ring $R_a$ is free over $\mathbb C[z^a]$, with basis
$1,z^{a+1},\ldots,z^{2a-1}$, obtained by sorting exponents by their
residues modulo $a$.  Reduction by the regular element $z^a$
therefore gives
\[
 R_a/(z^a)\simeq
 \mathbb C[y_1,\ldots,y_{a-1}]/(y_1,\ldots,y_{a-1})^2.
\]
Reduction of a minimal resolution by $y_0$ is exact and remains
minimal, so it preserves the Betti numbers.

Put $c=a-1$ and let $E$ have basis $y_1,\ldots,y_c$.
The latter quotient is $\mathbb C\oplus E$ with $E^2=0$.
Its Koszul complex has terms
$(\mathbb C\oplus E)\otimes\Lambda^iE$.  The differential vanishes
on $E\otimes\Lambda^iE$, while on $\Lambda^iE$ it is the natural
map
\[
 \delta_i(v_1\wedge\cdots\wedge v_i)
 =\sum_{j=1}^i(-1)^{j-1}v_j\otimes
       v_1\wedge\cdots\widehat v_j\cdots\wedge v_i.
\]
Exterior multiplication composed with $\delta_i$ is $i$ times
the identity, so $\delta_i$ is injective.
For $i\ge1$ the homology dimension is consequently
\[
 c\binom ci-\binom c{i+1}=i\binom{c+1}{i+1}.
\]
Summing the binomial identity proves the total.
\end{proof}

\subsection{One matrix and one sextic form}

\begin{corollary}\label{entry30}\label{orig188-30}\label{cor:matrix-sextic-syzygies}
Let $W=\mathbb C^{6N}$ and
\[
 B_N=\mathbb C[\operatorname{End}(W)\oplus\operatorname{Sym}^6W^*]
                   ^{\mathrm{SL}(W)}.
\]
For $N\ge16$, every algebra generating set of $B_N$ has at least
$a_N$ members.  If $m$ generators are used in a polynomial
presentation, every finite free resolution has total rank at least
\[
 2^{\max\{0,m-(6N)^2-\binom{6N+5}{6}\}}
 \ \ge\
 2^{\max\{0,a_N-(6N)^2-\binom{6N+5}{6}\}}.
\]
Thus the total rank grows doubly exponentially in $N$ for every
polynomial presentation of this fixed-degree invariant problem.
\end{corollary}

\begin{proof}
Decompose $W=W_1\oplus\cdots\oplus W_6$, with $\dim W_i=N$.
Choose a diagonal semisimple matrix $D$ acting by six distinct
rational scalars on these summands.  Its $\mathrm{SL}(W)$-orbit
is closed and has stabilizer
$H=S(\mathrm{GL}(W_1)\times\cdots\times\mathrm{GL}(W_6))$.
Restriction to this orbit, followed by evaluation at $D$, gives
a surjection
\[
 B_N\longrightarrow
 \mathbb C[\operatorname{Sym}^6W^*]^H.
\]
Indeed, invariants of the product of the orbit and the representation
identify with the $H$-invariants of the representation, and
restriction is surjective by reductivity.

The multihomogeneous summand
$W_1^*\otimes\cdots\otimes W_6^*$ is an $H$-stable direct summand
of $\operatorname{Sym}^6W^*$, so restriction gives a further
surjection to its $H$-invariant ring.  This ring equals its
$\mathrm{SL}(W_1)\times\cdots\times\mathrm{SL}(W_6)$-invariant
ring.  To see this, write $g_i=c_i h_i$ with $\det h_i=1$.
The condition $\prod_i\det g_i=1$ implies
$(\prod_i c_i)^N=1$, while every special-linear invariant has
degree divisible by $N$.  The additional central action is
therefore trivial on that invariant ring.
Dualizing the six factors identifies it with $A_N$.

Composing with $A_N\to R_{a_N}$ proves the generator lower bound.
The preceding total-rank argument applies, using
$\dim B_N\le(6N)^2+\binom{6N+5}{6}$.
\end{proof}

\section{Integer dilation spectra of three matroid intersections}
\label{sec:three-matroid-spectra}

For a matroid $M$ on a finite set $E$, let $P(M)$ be the convex hull of
the incidence vectors of its bases.  If $P\subseteq\mathbb R^E$ is a
nonempty rational polytope, define its integer dilation spectrum by
\[
 \mathcal D(P)=\{d\in\mathbb Z_{\ge0}:dP\cap\mathbb Z^E\ne\varnothing\}.
\]
This is an additive submonoid of $\mathbb Z_{\ge0}$ containing a positive
integer.  A numerical semigroup is an additive submonoid with finite
complement in $\mathbb Z_{\ge0}$.

\begin{theorem}\label{entry31}\label{orig188-31}\label{thm:three-matroid-spectrum}
Let $S=\langle a_1,\ldots,a_s\rangle$ be a numerical semigroup with
positive generators, and put
\[
 L=\sum_{i=1}^s\bigl(\lfloor\log_2a_i\rfloor+1\bigr).
\]
One can construct, in time polynomial in $L$, three rank-$N$ partition
matroids $M_1,M_2,M_3$ on the same set $E$, where
\[
 2\le N\le14L,\qquad |E|<3N,
\]
such that
\[
 P=P(M_1)\cap P(M_2)\cap P(M_3),\qquad \mathcal D(P)=S.
\]
Each partition block has capacity one.  In particular, all three matroids
are representable over every field.  The construction also supplies a
strictly positive rational point of $P$ and an integral, possibly signed,
solution of its defining balance equations with right-hand side one.
The column lattice of the combined incidence matrix is saturated.

For $s\ge2$, set
\begin{align*}
 C&=\sum_i\lfloor\log_2a_i\rfloor,\\
 A&=\sum_i\bigl(\lfloor\log_2a_i\rfloor+
                 \operatorname{popcount}(a_i)-1\bigr)+s-2.
\end{align*}
The precise sizes are
\[
 N=4C+5A+2,\qquad |E|=8C+13A+4.
\]
For every $n\ge N$, the same spectrum is realized by three rank-$n$
partition matroids on fewer than $3n$ elements, with all the other
properties retained.
\end{theorem}

\begin{proof}
For $s\ge2$, use the binary balance circuit of Lemma~\ref{lem:circuit}
and the integral tripartite lift of Lemma~\ref{lem:lift}.  Write $B$ for
the resulting vertex--edge incidence matrix.  The two integral maps give,
simultaneously for every integer $d\ge0$,
\[
 \exists z\in\mathbb Z_{\ge0}^E, Bz=d\mathbf1
 \quad\Longleftrightarrow\quad
 \exists t\in\mathbb Z_{\ge0}^s, \sum_i a_it_i=d.
\]
The inverse circuit map is integral and each lift fibre is a product
of transportation polytopes with integral margins.  Thus these maps
preserve integer feasibility at every dilation.

For each of the three vertex classes, partition $E$ by the incident
vertex and give every block capacity one.  This defines a rank-$N$
partition matroid $M_i$, and
\[
 P(M_1)\cap P(M_2)\cap P(M_3)=\{z\ge0:Bz=\mathbf1\}.
\]
The displayed equivalence proves its spectrum.  Standard coordinate
vectors indexed by vertices represent each matroid over every field.
The circuit has two degree-two rows per copy gate, one degree-two and
one degree-three row per addition gate, and one final degree-two row.
The formulas $N=\sum_R d_R$ and $|E|=\sum_R d_R^2$ give the stated
sizes.  Since $A\le2C+s-2$ and $L=C+s$, they imply $N\le14L$
and $|E|<3N$.

The point $t_i=1/(sa_i)$ has the strictly positive rational lift in
Lemma~\ref{lem:lift}.  The integral cokernel comparison in that lemma
and $\gcd(a_i)=1$ prove saturation.  A Bezout identity supplies a
signed integral unit population through the same circuit and signed
transportation maps.  Every index and coefficient has polynomial bit
length, so the construction and these witnesses are computable in
polynomial time.

If $s=1$, numericality forces $a_1=1$; use two isolated tripartite
edges.  Adjoining $n-N$ isolated edges adds common coloops whose
population coordinates equal $d$.  This proves the padding statement
and retains the lattice and positivity assertions.
\end{proof}

\begin{corollary}\label{entry32}\label{orig188-32}\label{cor:all-dilation-monoids}
The integer dilation spectra of nonempty intersections of three
partition-matroid base polytopes are precisely the additive submonoids
of $\mathbb Z_{\ge0}$ that contain a positive integer.
\end{corollary}

\begin{proof}
Every nonempty rational polytope has a rational point and hence a
nonempty positive integer dilation, while sums of feasible populations
show additivity.  Conversely, every additive submonoid of
$\mathbb Z_{\ge0}$ is finitely generated.  One way to see this is to
choose its least positive element and the least element of every residue
class that occurs.  The construction in the theorem works for arbitrary
positive generators; the coprimality assumption enters only the lattice
assertion.  A single generator can be repeated.  In fact, for general
generators the construction has
$\operatorname{Tor}(\operatorname{coker}B)\simeq
\mathbb Z/\gcd(a_i)\mathbb Z$.
\end{proof}

\begin{corollary}\label{entry33}\label{orig188-33}\label{cor:exponential-first-dilation}
For every integer $\ell\ge1$, there are three rank-$(18\ell+7)$
partition matroids on $42\ell+17$ elements whose base-polytope
intersection $P$ satisfies
\[
 \mathcal D(P)=\langle 2^\ell,2^\ell+1\rangle.
\]
Its first positive feasible integer dilation is $2^\ell$, and its
conductor is $2^\ell(2^\ell-1)$.  The combined incidence lattice is
saturated, the unit balance equations have a signed integral solution,
and $P$ has a strictly positive rational point.  Padding gives examples
in every rank $n\ge25$ with
$\ell=\lfloor(n-7)/18\rfloor$ and fewer than $3n$ elements.
\end{corollary}

\begin{proof}
Use the two generators $2^\ell,2^\ell+1$.  Their circuits have
$C=2\ell$ and $A=2\ell+1$.  The least positive semigroup element is
$2^\ell$.  For $a=2^\ell$, every integer at least $a(a-1)$ can be
written as $qa+r$ with $0\le r<a$ and $q\ge r$, and hence as
$(q-r)a+r(a+1)$.  The preceding integer $a(a-1)-1$ has residue $a-1$
modulo $a$ and is smaller than $(a-1)(a+1)$, so it is absent.
\end{proof}

\begin{proposition}\label{entry34}\label{orig188-34}\label{prop:first-dilation-exponential-upper}
If $P$ is a nonempty intersection of three rank-$n$ partition-matroid
base polytopes, with capacity one in every nonempty block, then
\[
 \min\bigl(\mathcal D(P)\setminus\{0\}\bigr)
 \le 3^{(3n-2)/2}.
\]
Consequently the largest possible first feasible dilation grows
exponentially in $n$, even when the combined incidence lattice is
saturated and its unit balance vector belongs to that lattice.
\end{proposition}

\begin{proof}
Write $P=\{x\ge0:Bx=\mathbf1\}$.  Each column of $B$ has three ones,
and the sums of the rows in each of its three classes are equal.
Thus $\operatorname{rank}B\le3n-2$.  The polytope is bounded, since
each coordinate belongs to a block of sum one.  At a vertex, the columns
indexed by the positive coordinates are linearly independent.  Choose
a nonsingular square submatrix on these columns.  Cramer's rule gives
a common denominator dividing its nonzero integral determinant, whose
absolute value is at most $3^{(3n-2)/2}$ by Hadamard's inequality.
Multiplying this vertex by its denominator gives a feasible integer
dilation.  Corollary~\ref{cor:exponential-first-dilation} supplies the
exponential lower bound under the additional lattice hypotheses.
\end{proof}

For two matroids, Edmonds' matroid intersection theorem gives a different
complete answer: whenever $P(M_1)\cap P(M_2)$ is nonempty, it contains
the incidence vector of a common basis, and its integer dilation spectrum
is $\mathbb Z_{\ge0}$ \cite{c188-EdmondsMatroidPolyhedra}.  Theorem~
\ref{thm:three-matroid-spectrum} describes how unrestricted this spectrum
becomes on adding a third partition matroid.  Here an integer point of
$dP$ is a population satisfying three sets of balance equations.  A
decomposition of that population into $d$ common bases would require
additional information.  In particular, when $1\notin S$, the three
matroids in the theorem have no common basis even though $dP$ contains
integer points for every $d\in S$.

Universality for three-way transportation polytopes has several established
forms.  De Loera and Onn give coordinate projections that preserve both
real and integer feasible sets for slim transportation programs
\cite{c188-DeLoeraOnn2006}.  Pr\r u\v sa and Werner give scaled coordinate
projections to fractional three-dimensional matching polytopes
\cite{c188-PrusaWerner2019}.  Yu proves universality at bounded line support
and realizes every vertex denominator by a construction of logarithmic
support size \cite{c188-Yu2026}.  The assertion proved here specifies the
entire set of feasible integer dilations, with uniform right-hand sides,
a saturated incidence lattice, an integral signed unit population, and
size linear in the binary length of the prescribed semigroup generators.

\begin{researchquestion}\label{entry35}\label{orig188-35}
For six tensor factors, what is the sharp asymptotic of the logarithm of the logarithm of the total Betti number in a minimal polynomial presentation? Is its leading term determined by the largest embedding dimension of a monomial curve quotient?
\end{researchquestion}

\enlargethispage{3\baselineskip}


\begin{thebibliography}{99}
\bibitem{c188-BercziBernathVizer2016} K.~B\'erczi, A.~Bern\'ath and M.~Vizer,
\emph{A note on V-free 2-matchings},
Electron. J. Combin. \textbf{23}(4) (2016), Paper P4.27.
\href{https://www.combinatorics.org/ojs/index.php/eljc/article/download/v23i4p27/pdf/}{Full text}.
\bibitem{c188-BurgisserIkenmeyer2015} P.~B\"urgisser and C.~Ikenmeyer,
\emph{Fundamental invariants of orbit closures},
arXiv:1511.02927v2 (2015).
\href{https://arxiv.org/abs/1511.02927}{arXiv:1511.02927}.
\bibitem{c188-DerksenMakam2017} H.~Derksen and V.~Makam,
\emph{Polynomial degree bounds for matrix semi-invariants},
Adv. Math. \textbf{310} (2017), 44--63.
\href{https://doi.org/10.1016/j.aim.2017.01.018}{doi:10.1016/j.aim.2017.01.018}.
\bibitem{c188-DerksenMakam2020} H.~Derksen and V.~Makam,
\emph{An exponential lower bound for the degrees of invariants of cubic forms
and tensor actions}, Adv. Math. \textbf{368} (2020), 107136.
\href{https://doi.org/10.1016/j.aim.2020.107136}{doi:10.1016/j.aim.2020.107136}.
\bibitem{c188-Matsubara2016} S.~Matsubara, \emph{The computational complexity of the Frobenius problem},
arXiv:1602.05657v2 (2016).
\href{https://arxiv.org/abs/1602.05657}{arXiv:1602.05657}.
\bibitem{c188-Sugita2008} A.~Sugita, \emph{Systematic generation of entanglement measures for pure states},
Phys. Rev. A \textbf{77} (2008), 052304.
\href{https://doi.org/10.1103/PhysRevA.77.052304}{doi:10.1103/PhysRevA.77.052304}.
\bibitem{c188-EdmondsMatroidPolyhedra} J.~Edmonds,
\emph{Submodular functions, matroids, and certain polyhedra},
Combinatorial Structures and Their Applications (Calgary, 1969),
Gordon and Breach, New York, 1970, 69--87.
\bibitem{c188-DeLoeraOnn2006} J.~A.~De Loera and S.~Onn,
\emph{All linear and integer programs are slim 3-way transportation programs},
SIAM J. Optim. \textbf{17} (2006), no.~3, 806--821,
\href{https://doi.org/10.1137/040610623}{doi:10.1137/040610623}.
\bibitem{c188-PrusaWerner2019} D.~Pr\r u\v sa and T.~Werner,
\emph{Solving LP relaxations of some NP-hard problems is as hard as
solving any linear program},
SIAM J. Optim. \textbf{29} (2019), no.~3, 1745--1771,
\href{https://doi.org/10.1137/17M1142922}{doi:10.1137/17M1142922}.
\enlargethispage{2\baselineskip}
\bibitem{c188-Yu2026} X.~Yu,
\emph{A sharp local threshold for integer feasibility in three-way
transportation polytopes}, preprint, 2026,
\url{https://optimization-online.org/2026/10/a-sharp-local-threshold-for-integer-feasibility-in-three-way-transportation-polytopes/}.
\end{thebibliography}
\end{document}